\documentclass[11pt]{article}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,longtable,array}
\usepackage{microtype}
\usepackage{needspace}
\usepackage[unicode,hyperfootnotes=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={A counterexample to the extension conjecture},
  pdfauthor={Qiyue Tang},pdfsubject={Extension conjecture},
  pdfkeywords={Extension conjecture, simple module, projective resolution, Koszul algebra}}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\pd}{\operatorname{pd}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Hilb}{\operatorname{Hilb}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\I}{\mathcal I}
\newcommand{\eps}{\varepsilon}
\newcommand{\du}{\vee}
\title{A counterexample to the extension conjecture}
\author{Qiyue Tang}
\date{November 30, 2026}
\makeatletter
\renewcommand{\@maketitle}{%
  \newpage\null\vskip 0.5em
  \begin{center}
    {\LARGE\@title\par}\vskip 1.1em
    {\normalsize\@author\par}\vskip 0.8em
    {\normalsize\@date\par}
  \end{center}\vskip 1em}
\makeatother

\begin{document}
\maketitle
\begin{abstract}
We construct a $387$-dimensional algebra over any field of characteristic zero
and a one-dimensional simple module with nonzero first self-extension and
vanishing self-extensions in every degree at least nine. This disproves the
extension conjecture of Liu and Morin (2004).
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Keywords.} Extension conjecture, simple module, projective
resolution, Koszul algebra.\par
\textit{2020 Mathematics Subject Classification.} Primary 16E30.
Secondary 16G10, 16S37.}
\endgroup

\tableofcontents
\clearpage

\section{Introduction}

Let $A$ be an Artin algebra and let $S$ be a simple right $A$-module.
The extension conjecture of Liu and Morin asserts that
\begin{equation}\label{eq:conjecture}
 \Ext^1_A(S,S)\ne0
 \quad\Longrightarrow\quad
 \Ext^n_A(S,S)\ne0
 \text{ for infinitely many }n.
\end{equation}
It appears as Conjecture~2.8 in \cite{LM}. Igusa, Liu and Paquette
restated it under the name extension conjecture in \cite[Conjecture 2.6]{ILP},
also recalling the earlier name extreme no loop conjecture.

The conjecture concerns the relation between the extension quiver and
projective resolutions. The vertices of the extension quiver are the
isomorphism classes of simple modules; a loop at $S$ records a nonzero
group $\Ext^1_A(S,S)$. The no loop conjecture asserts that
such a loop forces $A$ to have infinite global dimension. In the
finite-dimensional elementary case, its proof follows from Lenzing's
work on nilpotent elements, traces and Hochschild homology
\cite{Len}; see the historical discussion in \cite{ILP}.
Igusa proved the no loop theorem over algebraically closed fields by
algebraic $K$-theory \cite{Ig}.

The strong no loop conjecture, attributed to Zacharia, concerns the
particular simple module at a loop: it asserts that $S$ has infinite
projective dimension. Igusa, Liu and Paquette proved this for
finite-dimensional elementary algebras \cite[Theorem 2.2]{ILP}.
Their theorem also gives infinite injective dimension, and Morita
equivalence yields the assertion for every finite-dimensional algebra
over an algebraically closed field.

The extension conjecture asks for a further property of the resolution.
Indeed, suppose that $A$ is a finite-dimensional elementary algebra and
let $P_\bullet\to S$ be a minimal projective resolution. Write $P(S)$
for the projective cover of $S$. Each differential has image in the
radical of the next projective, and every homomorphism to $S$ kills
that radical. Thus $\operatorname{Hom}_A(P_\bullet,S)$ has zero
differential, and
\[
 \dim_k\Ext^n_A(S,S)
 =\text{the multiplicity of }P(S)\text{ in }P_n.
\]
The strong no loop theorem forces the resolution to continue
indefinitely. The extension conjecture predicts that this same
projective summand occurs in arbitrarily high terms.

Early results give nonvanishing in every positive degree under
additional hypotheses. For a bound quiver algebra $kQ/I$, Green,
Solberg and Zacharia proved that this holds if a loop $\alpha$ has a
power $\alpha^m\in I\setminus(IQ_++Q_+I)$, where $m\ge2$ and $Q_+$
is the ideal generated by the arrows \cite[Proposition 4.2]{GSZ}.
Thus $\alpha^m$ represents a nonzero minimal relation. Their criterion
applies to finite-dimensional monomial algebras, since the least
vanishing power of a loop is a minimal monomial relation. Liu and
Morin proved the same conclusion for a simple module with nonzero first
self-extension whose convex support is special biserial \cite[Theorem 2.7]{LM},
using the combinatorics of syzygies of string modules.

The example of Happel recorded after \cite[Proposition 4.2]{GSZ} has a simple
module $S$ with $\Omega^4S\simeq S$, where $\Omega$ denotes the kernel of a projective
cover, and
$\Ext^n(S,S)=0$ precisely for positive integers
$n\equiv3\pmod4$. Its first self-extension is nonzero, while its
periodicity gives nonzero self-extensions in arbitrarily high
degrees. This example explains the quantifier in
\eqref{eq:conjecture}.

Han proposed a proof for finite-dimensional elementary algebras using
recollements and differential graded algebras in 2013.
The preprint was withdrawn in 2014 because
an intermediate dg algebra had incorrectly been asserted to have
finite-dimensional total cohomology \cite{Han}.

Bouhada, Huang, Lin and Liu proved nonvanishing in every positive
degree for a simple module at a loop over a finite-dimensional
Koszul algebra whose quadratic dual is left or right noetherian
\cite[Theorem 3.15]{BHLL}. Kaufman extends the dual-algebra condition
to left or right coherence. His dissertation also treats standardly
graded two-vertex algebras of Loewy length at most four, and Koszul
algebras admitting a quadratic Gr\"obner basis \cite{Kaufman}.

For a finite-dimensional elementary algebra, Armenta obtains
\[
 \dim_k\Ext_A^n(S_x,S_x)\ge
 \dim_k\Ext_{e_xAe_x}^n(k,k)\ge1\qquad(n\ge1)
\]
when $e_xAe_x\ne ke_x$ and $e_yAe_x=0$ for every external
in-neighbour $y$ of $x$. Here $e_x$ is the vertex idempotent,
$S_x$ is its simple module, and an external in-neighbour is a vertex
$y\ne x$ with an arrow $y\to x$ \cite[Theorem 9.12]{Arm}.
Cibils, Lanzilotta, Marcos and Solotar
relate the extension conjecture to their $\tau$-Hochschild
(co)homology: for a bound quiver algebra with a loop, its validity
implies nonvanishing in infinitely many degrees for both theories
\cite[Proposition 6.11]{CLMS}.

Recent counterexamples to other homological conjectures lead to
related endomorphism algebras. For a pair $(T,M)$ in Chen's
construction, put $\Gamma=\End_T(T\oplus M)^{\mathrm{op}}$, and let
$e$ be the idempotent projecting onto $T$. The quotient map
$p:\Gamma\to\Gamma/\Gamma e\Gamma\cong k[\varepsilon]/(\varepsilon^2)$
has a unital algebra section $\sigma$
\cite[Corollary 6.9 and its proof]{Chen}.
Let $U$ be the right $\Gamma$-module obtained from the residue field
of this quotient. Inflation along $p$ and restriction along $\sigma$
are exact functors whose composite is the identity on quotient
modules. The induced maps on Yoneda extensions satisfy
$\sigma^*p^*=1$. Hence $\Ext^n_\Gamma(U,U)$ contains a copy of
$\Ext^n_{k[\varepsilon]/(\varepsilon^2)}(k,k)\cong k$ for every $n\ge0$.
The last calculation follows from the resolution with all positive
differentials given by multiplication by $\varepsilon$: its kernel
and image are both $(\varepsilon)$, and applying $\Hom(-,k)$ gives
zero differentials.

We give an explicit finite-dimensional counterexample.

\begin{theorem}\label{thm:main}
For every field $k$ of characteristic zero, there exist a
$387$-dimensional elementary $k$-algebra $A$ and a one-dimensional simple
right $A$-module $S$ such that
\begin{equation}\label{eq:series}
 \sum_{n\ge0}\dim_k\Ext_A^n(S,S)q^n
       =(1+q)(1+q^2+q^4)(1+q^3).
\end{equation}
In particular, $\dim_k\Ext_A^1(S,S)=1$ and
$\Ext_A^n(S,S)=0$ for every $n\ge9$.
Moreover, $\pd_A S=\id_A S=\infty$.
\end{theorem}

The algebra has a central subalgebra $B=k[t]/(t^3)$ and is free of rank
$129$ over $B$. Its presentation has seven vertices and twenty-four
arrows over $B$; Appendix~\ref{app:presentation} lists all thirty-nine
relations. An explicit projective resolution computes the groups in
\eqref{eq:series} in every degree.

The construction starts with a twelve-dimensional graded algebra $G$
and a degree-one derivation $d$ satisfying $d^2=[x,-]$ and $dx=z$.
Multiplication by $z$ is acyclic. A graded endomorphism algebra of seven
truncations of $G$ supplies a finite Koszul algebra containing $G$ as a
corner. Its dual coalgebra gives the relations of $A$. Tensoring the
corresponding curved Koszul module with the scalar resolution of $k$
over $B$, and adding two explicit terms, produces an ordinary projective
resolution. On applying $\Hom_A(-,S)$, one differential remains:
multiplication by $z$ together with contraction of a divided-power
variable. This gives \eqref{eq:series}.

Section~\ref{sec:core} proves the properties of $G$.
Section~\ref{sec:host} constructs the finite Koszul algebra. Its finite
linear-algebra verification is specified in
Appendix~\ref{app:certificate}, which lists the bases, every differential,
and nonzero minors proving exactness.
Sections~\ref{sec:algebra}--\ref{sec:ext} give the algebra, its projective
resolution, and the self-extension calculation.

\section{Conventions and Koszul complexes}\label{sec:prelim}

Throughout, $k$ is a field of characteristic zero. All tensor products
without a subscript are over $k$. Modules are right modules unless
another side is specified, and $\Ext$ denotes ordinary module extensions.
The symbols $\pd_A$ and $\id_A$ denote projective and injective dimension.
Algebras and their homomorphisms have units.
An algebra is elementary if its semisimple quotient is a product of
copies of $k$. For a graded vector space $V=\bigoplus_n V_n$, put
$\Hilb_V(q)=\sum_n(\dim_k V_n)q^n$ whenever the graded pieces are finite.
The notation $|v|$ denotes the degree of a homogeneous element or map;
$[a,b]=ab-ba$ denotes the ordinary commutator.
For homogeneous maps, we use
the graded tensor convention
\begin{equation}\label{eq:tensorsign}
 (f\otimes g)(v\otimes w)=(-1)^{|g||v|}f(v)\otimes g(w).
\end{equation}
A chain differential has degree $-1$; the internal degrees of the
graded algebras introduced below are nonnegative.

Let $E=\bigoplus_{i\in I}ke_i$ be a finite product of copies of $k$.
For an $E$-bimodule $V$, its tensor algebra is
$T_E(V)=\bigoplus_{r\ge0}V^{\otimes_E r}$, with
$V^{\otimes_E0}=E$.
For a finite graded $E$-algebra $F$ with $F_0=E$, we use the
\emph{componentwise dual with the same endpoints}:
\[
 e_i F_n^\du e_j=\Hom_k(e_iF_ne_j,k).
\]
The coproduct
\[
 e_iF_{r+s}^\du e_j\longrightarrow
 \bigoplus_\ell e_iF_r^\du e_\ell\otimes e_\ell F_s^\du e_j
\]
is defined by $\langle\Delta c,f\otimes g\rangle=\langle c,fg\rangle$.
Pairings here are ordinary componentwise evaluations. Formula
\eqref{eq:tensorsign} governs tensor products of operators. Associativity
of $F$ gives coassociativity of $F^\du$.
For $c\in e_iF_n^\du e_j$ with $n>0$, the full coproduct contains
$e_i\otimes c+c\otimes e_j$; the reduced coproduct omits these two
terms. The counit is the identity on $F_0^\du=E$ and is zero in
positive degrees.

A graded algebra $F$ with $F_0=E$ is Koszul if the simple modules
concentrated in degree zero have graded projective resolutions whose
$n$th terms are generated in degree $n$. We use the following form of
Koszul duality.

\begin{lemma}\label{lem:koszul}
Suppose that $F$ is finite-dimensional and Koszul, and put
$C^0=F^\du$. Define
\[
 R=T_E(C^0_1)\big/
 \big\langle\im(\Delta_{1,1}:C^0_2\longrightarrow
                         C^0_1\otimes_E C^0_1)\big\rangle.
\]
Then $R$ is Koszul, and $C^0\otimes_E R$ with the terminal contraction
differential is a projective resolution of $E$ as a right $R$-module.
Furthermore the cobar chain algebra
$T_E(s^{-1}C^0_{>0})$ has homology $R$ in degree zero and zero in
positive degrees. Here $s^{-1}$ lowers degree by one.
\end{lemma}

\begin{proof}
The componentwise pairing identifies the displayed relation space with
the annihilator of the quadratic relations of $F$. The endpoint-reversing
bimodule dual used in \cite[\S2.8]{BGS} gives the opposite algebra to
$R$. Koszulity is preserved by quadratic duality and by passing to the
opposite algebra \cite[Propositions 2.2.1 and 2.9.1]{BGS}, so $R$ is
Koszul.

Put $V=C^0_1$ and $W=\im\Delta_{1,1}$. Since $F$ is quadratic,
dualizing its degree-$n$ presentation identifies the iterated coproduct
of $C^0_n$ with
\[
 C^0_n=\bigcap_{r=0}^{n-2}
 V^{\otimes_E r}\otimes_E W\otimes_E
 V^{\otimes_E(n-r-2)}\ \subseteq\ V^{\otimes_E n}
 \qquad(n\ge2).
\]
Indeed, a dual functional descends to $F_n$ precisely when it annihilates
each tensor with a quadratic relation in any adjacent pair of positions.
These intersections are the coefficient spaces of the right Koszul
complex of $R$. Its differential removes the last degree-one coproduct
factor and multiplies that factor into $R$. The image of $C^0_2$ consists
of relations of $R$, so the differential squares to zero; Koszulity of
$R$ gives exactness \cite[\S\S2.8--2.10]{BGS}.

For the last assertion, fix an internal weight $w$. A word of length
$r$ in the cobar algebra has homological degree $w-r$. This finite
complex is dual to the weight-$w$ reduced bar complex of $F$.
To check signs, use $(-1)^{j-1}$ for merging positions $j,j+1$
in the bar differential. Multiply the dual of a word with component
degrees $n_1,\ldots,n_r$ by
$(-1)^{\sum_{j=1}^r(r-j)n_j}$. On splitting its $j$th factor
into degrees $p,q$, the exponent changes by
$\sum_{h<j}n_h+p$. The cobar sign is
$(-1)^{\sum_{h<j}(n_h-1)+p}$, so the combined sign is
$(-1)^{j-1}$, as required.
Koszulity means that its bar homology is concentrated in $r=w$.
Consequently the cobar homology is concentrated in degree zero.
Its degree-one boundaries are exactly the quadratic relations
displayed in the definition of $R$, proving the assertion about $H_0$.
\end{proof}

The same endpoint convention will be used over $B=k[t]/(t^3)$, replacing
$\Hom_k(-,k)$ by $\Hom_B(-,B)$ on each free component.

\section{A twelve-dimensional graded algebra}\label{sec:core}

Let $G$ be generated by $x,z,y$, of degrees $2,3,3$, respectively, with
relations
\begin{equation}\label{eq:Grelations}
 z^2=0,\quad zx=xz,\quad yx=xy+6xz,\quad yz=-zy,
 \quad y^2=12zy,\quad x^3=zy.
\end{equation}

\begin{lemma}\label{lem:G}
The elements
\begin{equation}\label{eq:Gbasis}
 x^i,\quad x^iz,\quad x^iy,\quad x^izy\qquad(0\le i\le2)
\end{equation}
form a basis of $G$. Left multiplication $m_z$ by $z$ satisfies
$\ker m_z=\im m_z$. There is a degree-one graded derivation $d$ of $G$
given by
\begin{equation}\label{eq:derivation}
 dx=z,\qquad dz=0,\qquad dy=-3x^2,
\end{equation}
and it satisfies $d^2(g)=xg-gx$ for every $g\in G$.
\end{lemma}

\begin{proof}
Put $H=k[x,z]/(z^2)$. Define an automorphism $\sigma$ and a
$\sigma$-derivation $h$ of $H$ by
\[
 \sigma(x)=x,\quad\sigma(z)=-z,
 \qquad h(f(x)+zg(x))=6xz f'(x).
\]
For $a=f+zg$ and $b=u+zv$, both
$h(ab)$ and $\sigma(a)h(b)+h(a)b$ equal $6xz(fu)'$.
Thus the Ore extension $H[y;\sigma,h]$, with
$ya=\sigma(a)y+h(a)$, is defined. Also
$h^2=0$ and $\sigma h+h\sigma=0$, so $y^2$ commutes with $H$.
The element $zy$ commutes with $H$ as well.

Write $p=y^2-12zy$. It commutes with $H$, and
\[
 yp-py=24z y^2=24zp.
\]
Hence the left ideal generated by $p$ is two-sided. Division by the
monic polynomial $p$ gives a quotient free as a left $H$-module on
$1,y$: the leading $y$-degree of a nonzero multiple of $p$ is at
least two.

In that quotient write $r=x^3-zy$. It commutes with $H$, and
\[
 [y,x^3]=18x^3z,\qquad [y,zy]=-2zy^2=0,
 \qquad [y,r]=18zr.
\]
Its generated left ideal is therefore two-sided. In the left
$k[x]$-basis $1,z,y,zy$, multiplication on the right by $r$ gives
\begin{align*}
 ar&=x^3a-a zy,& (bz)r&=x^3bz,\\
 (cy)r&=x^3cy+18cx^3z,& (fzy)r&=x^3fzy
 \qquad(a,b,c,f\in k[x]).
\end{align*}
These equations reduce the polynomial degree in each coordinate below
three. Conversely, if their sum has degree below three in all four
coordinates, its first and third coordinates force $a=c=0$, and its
second and fourth coordinates force $b=f=0$. This proves
\eqref{eq:Gbasis}.

Multiplication by $z$ sends $x^i$ to $x^iz$ and $x^iy$ to $x^izy$,
and kills the other six basis vectors. Thus its kernel and image are
the same six-dimensional graded subspace. In particular,
\begin{equation}\label{eq:Gquotient}
 \Hilb_{G/zG}(q)=(1+q^2+q^4)(1+q^3).
\end{equation}

Extend \eqref{eq:derivation} to the free graded algebra by the signed
Leibniz rule. On the first four relations in \eqref{eq:Grelations},
its values reduce to
\[
 0,\quad -2z^2,\quad -yz-zy-6z^2,
 \quad -3x^2z+3zx^2,
\]
respectively. For the remaining relations,
\[
 d(y^2)=3[y,x^2]=36x^2z=d(12zy),
 \qquad d(x^3)=3x^2z=d(zy).
\]
Thus $d$ descends to $G$. The square of an odd derivation is an even
derivation. On $x,z,y$ the two derivations $d^2$ and $[x,-]$ have
the respective values $0,0,-6xz$, and hence agree on $G$.
\end{proof}

\section{A finite Koszul algebra}\label{sec:host}

Set
\[
 \I=(1,3,5,6,8,9,11),\qquad
 (s_1,s_3,s_5,s_6,s_8,s_9,s_{11})=(0,1,2,3,4,5,6),
\]
and put $G_{\ge a}=\bigoplus_{j\ge a}G_j$ and
$M_a=G/G_{\ge a}$ for $a\in\I$. The ideal $G_{\ge a}$ is
two-sided. Let
\[
 F=\End_G\!\left(\bigoplus_{a\in\I}M_a\right).
\]
Composition is written as multiplication, with the rightmost map
applied first. A homogeneous map $M_a\to M_b$ of unshifted degree $j$
is given degree $j+s_a-s_b$ in $F$. Write $e_a$ for the projection
to $M_a$ and put $E=\bigoplus_{a\in\I}ke_a$.

Every map $f:M_a\to M_b$ is determined by $m=f(1)\in M_b$.
For unshifted degree $j$, the exact condition on $m$ is
\begin{equation}\label{eq:Homcondition}
 m\in(M_b)_j,\qquad mG_{\ge a}=0.
\end{equation}
If $g:M_b\to M_c$ has $g(1)=n$, then
$(gf)(1)=nm$ modulo $G_{\ge c}$, using representatives in $G$.
These formulas specify all the vector spaces and products of $F$.

\begin{proposition}\label{prop:F}
The algebra $F$ is nonnegatively graded, $F_0=E$, and $F$ is generated
over $E$ by $F_1$. Its graded dimensions, in degrees zero through ten,
are
\begin{equation}\label{eq:Fhilbert}
 (7,24,39,43,40,35,28,20,11,4,1).
\end{equation}
It is Koszul. The quadratic dual $R$ of Lemma~\ref{lem:koszul} has
graded dimensions $(7,24,42,40,16)$, and hence dimension $129$.
\end{proposition}

\begin{proof}
All the calculation takes place over $\Q$.
Appendix~\ref{app:certificate} gives the complete bases and matrices.
Use the basis \eqref{eq:Gbasis} and the products in
\eqref{eq:Grelations}. For each $a,b,j$, impose
\eqref{eq:Homcondition} on all basis vectors of $G_{\ge a}$.
The resulting nullspaces have the bases listed in
Appendix~\ref{app:certificate}. Shifting their degrees and composing by
multiplication in $G$ gives \eqref{eq:Fhilbert}.
In degree zero the computed basis consists exactly of the seven
identity maps. Let $J=F_{>0}$. It is nilpotent, and $F/J=E$, so $J=\rad F$.
The first differentials below have entries in $F_1$ and image $e_aJ$
for every $a$. Summing over $a$ gives $J=F_1F$, and comparison of
degrees gives $F_n=F_1F_{n-1}$ for every $n\ge1$.

The projective-cover calculation proceeds as follows.
For $P=\bigoplus_\lambda e_{a_\lambda}F$ with specified generator
degrees, a basis consists of pairs $(\lambda,f)$ with
$f\in e_{a_\lambda}F$. A map between such projectives is determined
by its values on the generators. Its value on $(\lambda,f)$ is
the assigned generator image multiplied on the right by $f$.
Take the entire rational kernel in each degree and right endpoint.
For this kernel $N$, multiply a basis by all positive-degree basis
elements of $F$ to obtain $NJ$. Choose homogeneous lifts of a basis
of $N/NJ$. A lift of endpoint $a$ and degree $r$ defines a map from
one copy of $e_aF$ generated in degree $r$.

These maps give a projective cover. Indeed, if their image is $L$,
then $N=L+NJ$, so $N/L=(N/L)J$. Nilpotence of $J$ implies $N=L$.
The induced map on tops is an isomorphism, which gives minimality.
For the displayed maps, Appendix~\ref{app:certificate} also proves
exactness directly. The listed minors give a lower bound for each
homogeneous block rank. Consecutive maps have product zero, and the
two adjacent rank bounds add to the dimension of the intervening
projective block. Thus each bound is the rank, the image equals the
kernel, and the last map is injective.

For the seven simple right modules the numbers of indecomposable
projective summands in positive degrees are as follows. Every
generator of $P_n$ has internal degree $n$.
\begin{center}
\begin{tabular}{c|rrrr}
\toprule
$a$&$P_1$&$P_2$&$P_3$&$P_4$\\\midrule
1&1&1&0&0\\
3&2&3&0&0\\
5&4&4&3&0\\
6&5&6&6&0\\
8&4&10&9&6\\
9&5&12&12&10\\
11&3&6&10&0\\\bottomrule
\end{tabular}
\end{center}
The zero kernels terminate the resolutions displayed in the table.
This proves Koszulity. Summing their multiplicities, including the
seven summands in degree zero, gives $(7,24,42,40,16)$ for the
quadratic dual by Lemma~\ref{lem:koszul}.
All matrices have rational entries; extension of scalars to any
characteristic-zero field preserves their kernels, ranks and
exactness.
\end{proof}

The module $M_{11}$ is $G$ itself. Evaluation at $1$ identifies
\begin{equation}\label{eq:corner}
 e_{11}Fe_{11}=\End_G(G)\cong G
\end{equation}
as graded algebras, where $g\in G$ acts by left multiplication.

Since $d$ raises degree, it induces an operator $d_a$ on every $M_a$.
For $f:M_a\to M_b$ of shifted degree $n$, define
\begin{equation}\label{eq:delta}
 \delta(f)=(-1)^{s_b}d_bf-(-1)^{n+s_a}fd_a.
\end{equation}

\begin{lemma}\label{lem:delta}
The map $\delta$ is a degree-one graded derivation of $F$, zero on
$E$. Let $X_0$ be the diagonal endomorphism given by left
multiplication by $x$, and put $Z_0=\delta(X_0)$. Then
\begin{equation}\label{eq:curv-identities}
 \delta^2(f)=X_0f-fX_0,\qquad
 \delta Z_0=0,\qquad X_0Z_0=Z_0X_0,\qquad Z_0^2=0.
\end{equation}
The $a$th diagonal entry of $Z_0$ is $(-1)^{s_a}$ times left
multiplication by $z$. At the vertex $11$, $X_0$ and $Z_0$
correspond to $x$ and $z$.
\end{lemma}

\begin{proof}
Let $f$ have unshifted degree $j$, and write $m=f(1)$. For a
homogeneous $v$ its value in \eqref{eq:delta} is
\[
 (-1)^{s_b}d(m)v+
 \big((-1)^{s_b+j}-(-1)^{n+s_a}\big)m d(v).
\]
Since $n=j+s_a-s_b$, the second coefficient is zero. The map
therefore remains right $G$-linear, with value $(-1)^{s_b}d(m)$
at $1$, and its shifted degree is $n+1$. Expanding
\eqref{eq:delta} on a composite proves the signed Leibniz rule.
The same formula gives $\delta(e_a)=0$.

Put $D_a=(-1)^{s_a}d_a$. Squaring the endomorphism differential gives
\[
 \delta^2(f)=D_b^2f-fD_a^2
       =(L_x-R_x)f-f(L_x-R_x)=[X_0,f].
\]
Here $L_x$ and $R_x$ denote left and right multiplication; the
right-multiplication terms cancel by right linearity of $f$.
The remaining identities follow from $dx=z$, $dz=0$, $xz=zx$
and $z^2=0$. Finally $s_{11}=6$ is even.
\end{proof}

\section{The ordinary algebra}\label{sec:algebra}

Let $B=k[t]/(t^3)$, $D=B\otimes E$, and let $C$ be the
componentwise $B$-dual of $B\otimes F$ with the same endpoints.
Write $C_n=(B\otimes F_n)^\du$, so $C_0=D$.
Let
\[
 \partial=(t\delta)^*:C_n\longrightarrow C_{n-1},
 \qquad \kappa(c)=\langle c,t^2X_0\rangle\quad(c\in C_2),
\]
where $\kappa$ takes values in the diagonal component of $D$ and
is zero on the off-diagonal components and on $C_n$ for $n\ne2$.
The star denotes ordinary transposition:
$\langle\partial c,f\rangle=t\langle c,\delta f\rangle$.
In addition to coassociativity, the signed Leibniz rule gives
\[
 \Delta\partial=(\partial\otimes1+1\otimes\partial)\Delta,
\]
with the tensor sign from \eqref{eq:tensorsign}.
Transposition of Lemma~\ref{lem:delta} gives
\begin{equation}\label{eq:coalcurv}
 \partial^2=(\kappa\otimes1-1\otimes\kappa)\Delta,
 \qquad \kappa\partial=0.
\end{equation}
The second equality follows from
$(t\delta)(t^2X_0)=t^3Z_0=0$.

Define an ordinary $B$-algebra
\begin{equation}\label{eq:Adefinition}
 A=T_D(C_1)\Big/
 \left\langle
     \sum \tau(c_1)\tau(c_2)+\tau(\partial c)+\kappa(c)
       \ :\ c\in C_2
 \right\rangle,
\end{equation}
where $\Delta_{1,1}c=\sum c_1\otimes c_2$ and $\tau$ denotes
the degree-one generator map, followed by the quotient map.
Thus $t$ is central. All three summands in a relation have weight
two if $t$ and every arrow have weight one.

\begin{proposition}\label{prop:flat}
The algebra $A$ is free of rank $129$ over $B$, and $A/tA=R$.
It has dimension $387$ over $k$ and semisimple quotient $E$.
\end{proposition}

\begin{proof}
Consider the tensor chain algebra
\[
 \Omega=T_D(s^{-1}C_{>0}).
\]
For $c\in C_n$ write $[c]=s^{-1}c$, of homological degree $n-1$.
Define a derivation $d_\Omega$ of degree $-1$ by
\begin{equation}\label{eq:cobar}
 d_\Omega[c]=-[\partial c]
       +\sum_{\substack{i+j=n\\i,j>0}}(-1)^i[c_1][c_2]
       -\kappa(c),\qquad c_1\in C_i,\quad c_2\in C_j.
\end{equation}
For $n=1$ the linear term is zero because $\delta(F_0)=0$.

For $n\le2$ the square is zero directly. For $n\ge3$, consider
first a threefold coproduct with component degrees $i,j,\ell$.
The two successive quadratic splittings have coefficients
\[
 (-1)^{i+j}(-1)^i=(-1)^j,\qquad
 (-1)^i(-1)^{i-1}(-1)^j=(-1)^{j-1},
\]
so their contributions cancel by coassociativity.
On a twofold coproduct component $c_1\otimes c_2$ of degrees $i,j$,
applying the linear part after the quadratic part gives
\[
 (-1)^{i+1}[\partial c_1][c_2]+[c_1][\partial c_2],
\]
whereas the reverse order gives
\[
 (-1)^i[\partial c_1][c_2]-[c_1][\partial c_2].
\]
Here the latter formula follows from the coderivation identity.
These terms cancel. The two linear operations give $[\partial^2c]$.
Inserting the constant operation in the first or second factor of a
quadratic term gives, respectively,
\[
 -[(\kappa\otimes1)\Delta c],
 \qquad +[(1\otimes\kappa)\Delta c].
\]
The sign of the second expression includes the Leibniz sign of
$[c_1]$. Their sum cancels $[\partial^2c]$ by
\eqref{eq:coalcurv}. Applying the constant operation after the
linear one gives $\kappa\partial c=0$; all operations on constants
are zero. These are all terms of $d_\Omega^2[c]$, so $d_\Omega^2=0$.

Degree-zero chains are words in $C_1$. Every degree-one word
contains exactly one $C_2$ factor and all other factors in $C_1$.
Its differential is a two-sided multiple of a defining relation in
\eqref{eq:Adefinition}, with a common minus sign. Thus
$H_0(\Omega)=A$.

Reduction modulo $t$ is the cobar algebra of $F^\du$.
Lemma~\ref{lem:koszul} gives
\[
 H_i(\Omega/t\Omega)=0\quad(i>0),\qquad
 H_0(\Omega/t\Omega)=R.
\]
Every chain term of $\Omega$ is $B$-free: all the coalgebra
components are finite free on each endpoint, and tensor products
over $D$ are direct sums of tensor products over $B$.
Put $\Omega_j=t^j\Omega$ for $0\le j\le3$.
Termwise freeness identifies $\Omega_j/\Omega_{j+1}$ with
$\Omega/t\Omega$ by multiplication by $t^j$. Thus there are short
exact sequences of chain complexes
\[
 0\longrightarrow\Omega_{j+1}\longrightarrow\Omega_j
 \longrightarrow\Omega/t\Omega\longrightarrow0
 \qquad(j=0,1,2),\qquad \Omega_3=0.
\]
Their long exact homology sequences, by descending induction in $j$,
give $H_i(\Omega_j)=0$ for $i>0$ and
\[
 0\longrightarrow H_0(\Omega_{j+1})
 \longrightarrow H_0(\Omega_j)\longrightarrow R\longrightarrow0.
\]
In particular, all inclusions on $H_0$ are injective.
Their images in $H_0(\Omega)=A$ are $t^jA$, since every degree-zero
chain is a cycle. Consequently
\[
 t^jA/t^{j+1}A\cong R\qquad(j=0,1,2),
\]
with these identifications induced by multiplication by $t^j$.
Lifts of a basis of $R$ generate $A$ over $B$: successively subtract
their spans modulo $t$, modulo $t^2$, and modulo $t^3=0$.
They define a surjection $B^{129}\to A$. Its source and target both
have $k$-dimension $3\cdot129$, so it is an isomorphism.
The scalar map $B\to A$ is injective as well: an element of its
kernel annihilates the nonzero free $B$-module $A$, and therefore is zero.

Finally $tA$ is nilpotent and $A/tA=R$ has positive-degree ideal
$R_{>0}$ with $(R_{>0})^5=0$ and quotient $E$. Its inverse image
$J_A$ satisfies $J_A^5\subseteq tA$, hence $J_A^{15}=0$.
The quotient by $J_A$ is $E$; hence $J_A$ is
$\rad A$. The semisimple quotient of $A$ is therefore $E$.
\end{proof}

Let $S=e_{11}E$, considered as a right $A$-module by the quotient
$A\to E$. Proposition~\ref{prop:flat} makes $S$ a one-dimensional
simple module.

\section{An ordinary projective resolution}\label{sec:resolution}

For a homogeneous diagonal $v\in B\otimes F_q$, define the
contraction $L_v:C_n\to C_{n-q}$ by
\[
 L_v(c)=\sum\langle c_1,v\rangle c_2
 \quad\text{if }\Delta_{q,n-q}c=\sum c_1\otimes c_2,
 \qquad\langle L_v(c),w\rangle=\langle c,vw\rangle.
\]
The map is zero when $n<q$.
Put $X=L_{X_0}$ and $Z=L_{Z_0}$. Their degrees are $-2$ and $-3$.
Contractions compose in reverse order, and
$X_0Z_0=Z_0X_0$, so
\begin{equation}\label{eq:XZ}
 XZ=ZX,\qquad Z^2=0.
\end{equation}

On $K=C\otimes_D A$, define a degree-$-1$ operator
\begin{equation}\label{eq:DK}
 D_K(c\otimes a)=\partial c\otimes a+
       (-1)^n\sum c_1\otimes\tau(c_2)a,
 \qquad c\in C_n,
 \quad\Delta_{n-1,1}c=\sum c_1\otimes c_2.
\end{equation}
The terminal term is zero for $n=0$.
All these maps preserve the left endpoint.

\begin{lemma}\label{lem:K}
The operators on $K$ satisfy
\begin{equation}\label{eq:Kidentities}
 D_K^2=t^2X,\qquad
 D_KX-XD_K=-tZ,\qquad D_KZ+ZD_K=0.
\end{equation}
\end{lemma}

\begin{proof}
Write $D_K=\partial+T$, where $T$ is the terminal contraction in
\eqref{eq:DK}. The two signs in $T^2$ multiply to
$(-1)^n(-1)^{n-1}=-1$. In $\partial T+T\partial$ the terms
with $\partial$ on the first coproduct factor cancel. The remaining
term, on $\Delta_{n-2,2}c$, is
\[
 -\sum c_1\otimes\tau(\partial c_2)a.
\]
Together these give the negative of the quadratic and linear terms
of \eqref{eq:Adefinition} on the terminal factor. By that relation,
their sum is the right curvature term $(1\otimes\kappa)\Delta$.
It cancels the negative right curvature in $\partial^2$ from
\eqref{eq:coalcurv}. The remaining left curvature is $t^2X$.

For diagonal $v$ of degree $q$, the Leibniz rule, evaluated on a
product $vw$, gives
\begin{equation}\label{eq:contractionrules}
 L_v\partial=L_{t\delta v}+(-1)^q\partial L_v.
\end{equation}
Coassociativity and the terminal sign give
$TL_v=(-1)^qL_vT$: removing $q$ degrees from the first end
changes the terminal sign by $(-1)^q$.
Substitute $v=X_0$, of degree two, into
\eqref{eq:contractionrules}; since $\delta X_0=Z_0$ this gives
$D_KX-XD_K=-tZ$. Substituting $v=Z_0$, of degree three and
with $\delta Z_0=0$, gives $D_KZ+ZD_K=0$.
\end{proof}

Let $Q=\Lambda_B(e)\otimes_B\Gamma_B(u)$ be the tensor product
of an exterior algebra and a divided-power algebra, where $|e|=1$
and $|u|=2$. The notation $u^{[j]}$ denotes the divided powers:
\[
 u^{[r]}u^{[s]}=\binom{r+s}{r}u^{[r+s]},\qquad
 u^{[0]}=1,\qquad u=u^{[1]}.
\]
The element $e$ commutes with $u$, and $e^2=0$. Define
\begin{equation}\label{eq:Qdiff}
 d_Q(u^{[j]})=t^2e u^{[j-1]}\quad(j\ge1),\qquad
 d_Q(eu^{[j]})=t u^{[j]},\qquad d_Q(1)=0.
\end{equation}
These formulas give a derivation. For two divided powers with
$r,s\ge1$, its Leibniz rule is the identity
\[
 \binom{r+s}{r}
 =\binom{r+s-1}{r-1}+\binom{r+s-1}{r}.
\]
Products with $1$ follow from $d_Q(1)=0$, and products containing
$e$ follow from $e^2=0$ and $|e|=1$.
Its square on a basis element is a multiple of $t^3$, hence is zero.
Thus $Q$, augmented by $B\to k$, is the scalar free resolution
\[
 \cdots\xrightarrow{t}B\xrightarrow{t^2}B
       \xrightarrow{t}B\longrightarrow k\longrightarrow0.
\]
It is exact because $\ker(t)=(t^2)$ and $\ker(t^2)=(t)$ in $B$.

Let $\mu_e$ and $\mu_u$ be left multiplication by $e$ and $u$ on
$Q$. In particular,
$\mu_u(e^\eps u^{[j]})=(j+1)e^\eps u^{[j+1]}$
for $j\ge0$ and $\eps\in\{0,1\}$.
On the graded right $A$-module $P=Q\otimes_B K$ put
\begin{equation}\label{eq:Pdiff}
 d_P=d_Q\otimes1+1\otimes D_K
             -t\mu_e\otimes X+\mu_u\otimes Z.
\end{equation}
Each term has total homological degree $-1$, with the convention
\eqref{eq:tensorsign}.

\begin{proposition}\label{prop:P}
The complex $(P,d_P)$, augmented by $A\to E$, is a projective
resolution of $E$ as a right $A$-module. Its direct summand
$e_{11}P$ is a projective resolution of $S$.
\end{proposition}

\begin{proof}
Write the four summands of \eqref{eq:Pdiff} as
$D_0,D_1,U_1,U_2$, respectively. Formula \eqref{eq:Qdiff} gives
\[
 d_Q\mu_e+\mu_ed_Q=t,\qquad
 d_Q\mu_u-\mu_ud_Q=t^2\mu_e.
\]
The complete list of terms in the square is
\begin{align*}
 D_0^2&=U_1^2=U_2^2=0,\\
 D_1^2&=t^2(1\otimes X),\\
 D_0D_1+D_1D_0&=0,\\
 D_0U_1+U_1D_0&=-t^2(1\otimes X),\\
 D_1U_1+U_1D_1&=t\mu_e\otimes(D_KX-XD_K)
                         =-t^2\mu_e\otimes Z,\\
 D_0U_2+U_2D_0&=t^2\mu_e\otimes Z,\\
 D_1U_2+U_2D_1&=\mu_u\otimes(D_KZ+ZD_K)=0,\\
 U_1U_2+U_2U_1&=-t\mu_e\mu_u\otimes XZ
                 +t\mu_u\mu_e\otimes ZX=0.
\end{align*}
Here $U_1^2=0$ uses $e^2=0$, $U_2^2=0$ uses $Z^2=0$, and
the last equality uses $XZ=ZX$ together with the sign incurred
when the odd operator $Z$ passes the odd operator $\mu_e$.
Lemma~\ref{lem:K} shows that all terms cancel. Thus $d_P^2=0$.

Each $K_n$ is a finite direct sum of right projectives $e_aA$.
It is also $B$-free: each $e_aA$ is a finite projective $B$-module
by Proposition~\ref{prop:flat}, and $B$ is local. Thus all terms
of $P$ are finite projective right $A$-modules.

Filter $P$ increasingly by coalgebra degree:
\[
 \mathcal F_rP_n=\bigoplus_{0\le a\le r} Q_{n-a}\otimes_B K_a,
 \qquad Q_b=0\ (b<0).
\]
On the associated graded complex, the only term preserving $a$
is $d_Q\otimes1$. As $K_a$ is $B$-free, the first homology page is
\[
 E^1_{a,b}=
 \begin{cases}
 K_a/tK_a,&b=0,\\
 0,&b>0.
 \end{cases}
\]
The next differential is the terminal contraction on
$(C/tC)\otimes_E R$. The term $\partial=t\delta^*$ is zero
modulo $t$, and the two other perturbations lower coalgebra degree
by two and three. The terminal differential in degree $a$ has
the scalar factor $(-1)^a$, which leaves its kernel and image
unchanged. Lemma~\ref{lem:koszul} therefore gives
\[
 E^2_{a,b}=
 \begin{cases}
 E,&(a,b)=(0,0),\\
 0,&\text{otherwise}.
 \end{cases}
\]
All subsequent pages are equal to this one. The filtration is
bounded by $0\le a\le10$ on the entire complex, because $C_a=0$
for $a>10$. The associated spectral sequence thus converges to
$H_*(P)$. It follows that $H_n(P)=0$ for $n>0$ and $H_0(P)=E$.

The degree-one differential has image
$tA+\tau(C_1)A$, the kernel of $A\to E$. This identifies the
augmentation. Every operator preserves the left $D$-action:
$\delta$ vanishes on the idempotents, while $X_0,Z_0$ are
diagonal. Multiplying the entire complex on the left by $e_{11}$
therefore gives an exact direct summand with augmentation to $S$.
\end{proof}

\section{The self-extension groups}\label{sec:ext}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Propositions~\ref{prop:flat} and \ref{prop:P} give the algebra
$A$, its simple module $S$, and a projective resolution of $S$.
Apply $\Hom_A(-,S)$ to $e_{11}P$, using the cochain differential
$f\mapsto f d_P$.

For $b=2j+\eps$, with $j\ge0$ and $\eps\in\{0,1\}$, write
$h_b$ for the dual of $e^\eps u^{[j]}$ modulo $t$.
The same endpoint pairing and \eqref{eq:corner} identify the
cochain space of bidegree $(a,b)$ with
\[
 G_a\otimes kh_b,
 \qquad\text{of total degree }a+b.
\]
Indeed, a homomorphism from $e_vA$ to $S=e_{11}E$ is zero
unless $v=11$, and then is a scalar. Hence the two endpoints
of the contributing coalgebra component are both $11$.

Every term of \eqref{eq:Pdiff} containing $t$ is killed by $S$,
as is the terminal arrow term. Only $\mu_u\otimes Z$ remains.
The transpose of $Z=L_{Z_0}$ at the marked corner is
multiplication by $z$. Multiplication by $u$ sends
$e^\eps u^{[j-1]}$ to $j e^\eps u^{[j]}$.
Including the tensor sign therefore gives the exact cochain
differential
\begin{equation}\label{eq:Homdiff}
 d(g\otimes h_b)=
     (-1)^b\left\lfloor\frac b2\right\rfloor
                  zg\otimes h_{b-2},
\end{equation}
where the right side is zero for $b=0,1$.
Its bidegree is $(3,-2)$ and its total degree is one.

We compute this entire cochain complex explicitly. Put
\[
 V=\operatorname{span}_k\{1,x,x^2,y,xy,x^2y\}.
\]
Lemma~\ref{lem:G} gives $G=V\oplus zV$, and multiplication by $z$
identifies $V$ with $zV$. Define a map of total degree $-1$ by
\begin{equation}\label{eq:Homcontraction}
 H(v\otimes h_b)=0,\qquad
 H(zv\otimes h_b)=
 \frac{(-1)^b}{\lfloor b/2\rfloor+1}\,v\otimes h_{b+2}
 \quad(v\in V,\ b\ge0).
\end{equation}
Every denominator is nonzero in $k$.
Let $\pi$ be the projection onto $V\otimes(kh_0\oplus kh_1)$
along all other basis summands. On $zv\otimes h_b$ the composite
$dH$ is the identity and $Hd=0$. On $v\otimes h_b$ with $b\ge2$,
the composite $Hd$ is the identity and $dH=0$. On
$V\otimes(kh_0\oplus kh_1)$ both composites are zero. Therefore
\[
 dH+Hd=1-\pi .
\]
Thus the cochain complex retracts onto
$V\otimes(kh_0\oplus kh_1)$ with zero differential.
Since $V\cong G/zG$ as graded vector spaces, its cohomology is
$(G/zG)\otimes(kh_0\oplus kh_1)$.
Using \eqref{eq:Gquotient} gives
\[
 \sum_{n\ge0}\dim_k\Ext_A^n(S,S)q^n
       =(1+q)\Hilb_{G/zG}(q)
       =(1+q)(1+q^2+q^4)(1+q^3).
\]
The coefficients in degrees zero through eight are
$1,1,1,2,2,2,1,1,1$; all higher coefficients vanish.

The first self-extension also has a direct description.
Send $e_{11}$ to $1$, every other idempotent and all arrows
to zero, and $t$ to its class in $B/(t^2)$.
All relations \eqref{eq:Adefinition} hold under this map,
so it makes $B/(t^2)$ an $A$-module in an exact sequence
\[
 0\longrightarrow S\longrightarrow B/(t^2)
        \longrightarrow S\longrightarrow0.
\]
The inclusion sends $1$ to $t$, and the surjection is reduction
modulo $t$. Both end terms have the action of $S$. A splitting would
identify the middle term with $S\oplus S$, on which $t$ is zero,
whereas $t$ acts nontrivially on $B/(t^2)$.

Finally, restriction from $A$ to $B$ carries projective modules
to projective modules by the freeness in
Proposition~\ref{prop:flat}. It carries injectives to injectives
as well: it is right adjoint to the exact induction functor
$-\otimes_B A$. As a $B$-module, $S$ is $k$. Applying
$\Hom_B(-,k)$ to \eqref{eq:Qdiff} gives a zero differential
and one copy of $k$ in every degree. Thus
$\Ext_B^n(k,k)=k$ for all $n\ge0$, proving both
$\pd_B k=\infty$ and $\id_B k=\infty$. A finite projective
or injective resolution of $S$ over $A$ would restrict to one
over $B$. Consequently $\pd_A S=\id_A S=\infty$.
\end{proof}

\appendix
\section{A presentation by arrows and relations}\label{app:presentation}

The coefficient ring is $B=k[t]/(t^3)$, with central $t$.
The vertices are $1,3,5,6,8,9,11$. An arrow $v:a\to b$
belongs to $e_bAe_a$. Products are composed from right to left.
The arrow labels below use the dual basis of $F_1$ in which
the indicated right $G$-module map has the given value at $1$.

\begin{center}\small
\begin{tabular}{ccc|ccc}
\toprule
Arrow&Endpoints&Value at $1$&Arrow&Endpoints&Value at $1$\\\midrule
$v_1$&$3\to1$&$1$&$v_{13}$&$5\to8$&$y$\\
$v_2$&$1\to3$&$x$&$v_{14}$&$5\to8$&$z$\\
$v_3$&$5\to3$&$1$&$v_{15}$&$6\to8$&$x$\\
$v_4$&$1\to5$&$y$&$v_{16}$&$9\to8$&$1$\\
$v_5$&$1\to5$&$z$&$v_{17}$&$5\to9$&$x^2$\\
$v_6$&$3\to5$&$x$&$v_{18}$&$6\to9$&$y$\\
$v_7$&$6\to5$&$1$&$v_{19}$&$6\to9$&$z$\\
$v_8$&$1\to6$&$x^2$&$v_{20}$&$8\to9$&$x$\\
$v_9$&$3\to6$&$y$&$v_{21}$&$11\to9$&$1$\\
$v_{10}$&$3\to6$&$z$&$v_{22}$&$8\to11$&$y$\\
$v_{11}$&$5\to6$&$x$&$v_{23}$&$8\to11$&$z$\\
$v_{12}$&$8\to6$&$1$&$v_{24}$&$9\to11$&$x$\\\bottomrule
\end{tabular}\end{center}

All the following expressions are zero. They are obtained by
transposing multiplication $F_1\otimes_E F_1\to F_2$,
$\delta:F_1\to F_2$, and the coordinates of $X_0$ in $F_2$,
respectively, as in \eqref{eq:Adefinition}.
\begingroup\small
\begin{longtable}{r l}
1.&$v_1v_3$\\
2.&$v_2v_1+v_3v_6+t^2e_3$\\
3.&$v_3v_7$\\
4.&$v_6v_2+v_7v_8-3tv_4$\\
5.&$v_4v_1+v_7v_9$\\
6.&$v_5v_1+v_7v_{10}+tv_6$\\
7.&$v_6v_3+v_7v_{11}+t^2e_5$\\
8.&$v_7v_{12}$\\
9.&$v_9v_2+v_{11}v_4$\\
10.&$6v_9v_2+v_{10}v_2+v_{11}v_5-2tv_8$\\
11.&$v_8v_1+v_{11}v_6+3tv_9$\\
12.&$v_9v_3+v_{12}v_{13}$\\
13.&$v_{10}v_3+v_{12}v_{14}-tv_{11}$\\
14.&$v_{11}v_7+v_{12}v_{15}+t^2e_6$\\
15.&$v_{12}v_{16}$\\
16.&$12v_{13}v_4-v_{13}v_5+v_{14}v_4+v_{15}v_8$\\
17.&$v_{13}v_6+v_{15}v_9$\\
18.&$6v_{13}v_6+v_{14}v_6+v_{15}v_{10}$\\
19.&$v_{15}v_{11}+v_{16}v_{17}-3tv_{13}$\\
20.&$v_{13}v_7+v_{16}v_{18}$\\
21.&$v_{14}v_7+v_{16}v_{19}+tv_{15}$\\
22.&$v_{15}v_{12}+v_{16}v_{20}+t^2e_8$\\
23.&$v_{16}v_{21}$\\
24.&$v_{17}v_4+v_{18}v_8$\\
25.&$v_{17}v_5+12v_{18}v_8+v_{19}v_8$\\
26.&$v_{17}v_6+12v_{18}v_9-v_{18}v_{10}+v_{19}v_9$\\
27.&$v_{18}v_{11}+v_{20}v_{13}$\\
28.&$6v_{18}v_{11}+v_{19}v_{11}+v_{20}v_{14}-2tv_{17}$\\
29.&$v_{17}v_7+v_{20}v_{15}+3tv_{18}$\\
30.&$v_{18}v_{12}+v_{21}v_{22}$\\
31.&$v_{19}v_{12}+v_{21}v_{23}-tv_{20}$\\
32.&$v_{20}v_{16}+v_{21}v_{24}+t^2e_9$\\
33.&$12v_{22}v_{13}-v_{22}v_{14}+v_{23}v_{13}+v_{24}v_{17}$\\
34.&$v_{22}v_{15}+v_{24}v_{18}$\\
35.&$6v_{22}v_{15}+v_{23}v_{15}+v_{24}v_{19}$\\
36.&$v_{24}v_{20}-3tv_{22}$\\
37.&$v_{22}v_{16}$\\
38.&$v_{23}v_{16}+tv_{24}$\\
39.&$v_{24}v_{21}+t^2e_{11}$
\end{longtable}
\endgroup

As a $k$-quiver presentation, there is also a loop $te_a$ at each
vertex; the relations $t^3=0$ and centrality of $t$ are imposed.
This convention accounts for the seven scalar loops separately
from the twenty-four arrows in the table.

\section{The finite exact certificate}\label{app:certificate}
This appendix gives the multiplication table, the complete Hom-space bases,
the matrices of the seven linear resolutions, and nonzero minors proving their
exactness. All entries belong to $\mathbb Q$.

\subsection{Multiplication and Hom-space bases}
Order the basis of $G$ as
\[
 \mathcal B=(1,x,z,y,x^2,xz,xy,zy,x^2z,x^2y,xzy,x^2zy).
\]
In the following two tables, the row is the left factor and the column is the
right factor. Thus every product needed below is specified.

\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{c|cccccc}\toprule
$\cdot$ & $1$ & $x$ & $z$ & $y$ & $x^{2}$ & $xz$\\\midrule
$1$ & $1$ & $x$ & $z$ & $y$ & $x^{2}$ & $xz$\\
$x$ & $x$ & $x^{2}$ & $xz$ & $xy$ & $zy$ & $x^{2}z$\\
$z$ & $z$ & $xz$ & $0$ & $zy$ & $x^{2}z$ & $0$\\
$y$ & $y$ & $6xz+xy$ & $-zy$ & $12zy$ & $12x^{2}z+x^{2}y$ & $-xzy$\\
$x^{2}$ & $x^{2}$ & $zy$ & $x^{2}z$ & $x^{2}y$ & $xzy$ & $0$\\
$xz$ & $xz$ & $x^{2}z$ & $0$ & $xzy$ & $0$ & $0$\\
$xy$ & $xy$ & $6x^{2}z+x^{2}y$ & $-xzy$ & $12xzy$ & $0$ & $-x^{2}zy$\\
$zy$ & $zy$ & $xzy$ & $0$ & $0$ & $x^{2}zy$ & $0$\\
$x^{2}z$ & $x^{2}z$ & $0$ & $0$ & $x^{2}zy$ & $0$ & $0$\\
$x^{2}y$ & $x^{2}y$ & $0$ & $-x^{2}zy$ & $12x^{2}zy$ & $0$ & $0$\\
$xzy$ & $xzy$ & $x^{2}zy$ & $0$ & $0$ & $0$ & $0$\\
$x^{2}zy$ & $x^{2}zy$ & $0$ & $0$ & $0$ & $0$ & $0$\\
\bottomrule\end{tabular}\end{center}
\begin{center}\small\renewcommand{\arraystretch}{1.18}
\begin{tabular}{c|cccccc}\toprule
$\cdot$ & $xy$ & $zy$ & $x^{2}z$ & $x^{2}y$ & $xzy$ & $x^{2}zy$\\\midrule
$1$ & $xy$ & $zy$ & $x^{2}z$ & $x^{2}y$ & $xzy$ & $x^{2}zy$\\
$x$ & $x^{2}y$ & $xzy$ & $0$ & $0$ & $x^{2}zy$ & $0$\\
$z$ & $xzy$ & $0$ & $0$ & $x^{2}zy$ & $0$ & $0$\\
$y$ & $18xzy$ & $0$ & $-x^{2}zy$ & $24x^{2}zy$ & $0$ & $0$\\
$x^{2}$ & $0$ & $x^{2}zy$ & $0$ & $0$ & $0$ & $0$\\
$xz$ & $x^{2}zy$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$xy$ & $18x^{2}zy$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$zy$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$x^{2}z$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$x^{2}y$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$xzy$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
$x^{2}zy$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$\\
\bottomrule\end{tabular}\end{center}
The derivation on this basis is
\[
\begin{aligned}
 &d(1)=0,\quad d(x)=z,\quad d(z)=0,\quad d(y)=-3x^2,\\
 &d(x^2)=2xz,\quad d(xz)=0,\quad d(xy)=-2zy,\quad d(zy)=3x^2z,\\
 &d(x^2z)=0,\quad d(x^2y)=-xzy,\quad d(xzy)=0,\quad d(x^2zy)=0.
\end{aligned}
\]
For $m\in\mathcal B$ and $a,b\in\I$, let $[m]_{ba}$ denote the map
$M_a\to M_b$ taking $1$ to $m$, whenever $mG_{\geq a}=0$ modulo $G_{\geq b}$.
Its degree in $F$ is $|m|+s_a-s_b$. The next table lists exactly the permissible
$m$, in the order induced by $\mathcal B$; their maps form a basis of $e_bFe_a$.

\begin{longtable}{ccp{0.77\linewidth}}\toprule $a$&$b$&Values at $1$\\\midrule\endhead
1&1&$1$\\
1&3&$x$\\
1&5&$z,y,x^{2}$\\
1&6&$x^{2},xz,xy$\\
1&8&$zy,x^{2}z,x^{2}y$\\
1&9&$x^{2}z,x^{2}y,xzy$\\
1&11&$x^{2}zy$\\
\addlinespace[2pt]
3&1&$1$\\
3&3&$1,x$\\
3&5&$x,z,y,x^{2}$\\
3&6&$z,y,x^{2},xz,xy$\\
3&8&$xz,xy,zy,x^{2}z,x^{2}y$\\
3&9&$zy,x^{2}z,x^{2}y,xzy$\\
3&11&$xzy,x^{2}zy$\\
\addlinespace[2pt]
5&1&$1$\\
5&3&$1,x$\\
5&5&$1,x,z,y,x^{2}$\\
5&6&$x,z,y,x^{2},xz,xy$\\
5&8&$z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y$\\
5&9&$x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy$\\
5&11&$zy,x^{2}z,x^{2}y,xzy,x^{2}zy$\\
\addlinespace[2pt]
6&1&$1$\\
6&3&$1,x$\\
6&5&$1,x,z,y,x^{2}$\\
6&6&$1,x,z,y,x^{2},xz,xy$\\
6&8&$x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y$\\
6&9&$z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy$\\
6&11&$xz,xy,zy,x^{2}z,x^{2}y,xzy,x^{2}zy$\\
\addlinespace[2pt]
8&1&$1$\\
8&3&$1,x$\\
8&5&$1,x,z,y,x^{2}$\\
8&6&$1,x,z,y,x^{2},xz,xy$\\
8&8&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y$\\
8&9&$x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy$\\
8&11&$z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy,x^{2}zy$\\
\addlinespace[2pt]
9&1&$1$\\
9&3&$1,x$\\
9&5&$1,x,z,y,x^{2}$\\
9&6&$1,x,z,y,x^{2},xz,xy$\\
9&8&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y$\\
9&9&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy$\\
9&11&$x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy,x^{2}zy$\\
\addlinespace[2pt]
11&1&$1$\\
11&3&$1,x$\\
11&5&$1,x,z,y,x^{2}$\\
11&6&$1,x,z,y,x^{2},xz,xy$\\
11&8&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y$\\
11&9&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy$\\
11&11&$1,x,z,y,x^{2},xz,xy,zy,x^{2}z,x^{2}y,xzy,x^{2}zy$\\
\addlinespace[2pt]
\bottomrule\end{longtable}
Here is also a rank certificate for the annihilator calculation defining this
table. Fix $(a,b)$ and an unshifted degree $j$. Each candidate is a linear
combination of the elements of $\mathcal B_j=\{m\in\mathcal B:|m|=j\}$, with $j<b$.
For $h\in\mathcal B$ with $|h|\geq a$ and $v\in\mathcal B$ with $|v|<b$,
write $\lambda_{h,v}(m)$ for the coefficient of $v$ in $mh$.
In each row below, the column list consists of all excluded candidates in that
degree. The displayed pairs $(h,v)$ give rows of their constraint matrix.
The determinant is nonzero. Every included candidate has all constraints zero,
as the multiplication table shows. Hence the listed kernels are exact.
When several pairs $(a,b)$ occur on one line, the same minor applies to each.

\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{p{.30\linewidth}p{.16\linewidth}p{.32\linewidth}r}\toprule $(a,b)$&Columns&Rows $(h,v)$&Determinant\\\midrule\endhead
$(1,3)$, $(1,5)$, $(1,6)$, $(1,8)$, $(1,9)$, $(1,11)$&$1$&$(x,x)$&$1$\\
$(1,5)$, $(1,6)$, $(1,8)$, $(1,9)$, $(1,11)$&$x$&$(x,x^{2})$&$1$\\
$(1,6)$, $(1,8)$, $(1,9)$, $(1,11)$&$z,y$&$(x,xz), (x,xy)$&$1$\\
$(1,8)$, $(1,9)$, $(1,11)$&$x^{2}$&$(x,zy)$&$1$\\
$(1,8)$, $(1,9)$, $(1,11)$&$xz,xy$&$(x,x^{2}z), (x,x^{2}y)$&$1$\\
$(1,9)$, $(1,11)$&$zy$&$(x,xzy)$&$1$\\
$(1,11)$, $(3,11)$&$x^{2}z,x^{2}y$&$(z,x^{2}zy), (y,x^{2}zy)$&$1$\\
$(1,11)$&$xzy$&$(x,x^{2}zy)$&$1$\\
$(3,5)$, $(3,6)$, $(3,8)$, $(3,9)$, $(3,11)$&$1$&$(z,z)$&$1$\\
$(3,6)$, $(3,8)$, $(3,9)$, $(3,11)$&$x$&$(z,xz)$&$1$\\
$(3,8)$, $(3,9)$, $(3,11)$&$z,y$&$(z,zy), (y,zy)$&$1$\\
$(3,8)$, $(3,9)$, $(3,11)$&$x^{2}$&$(z,x^{2}z)$&$1$\\
$(3,9)$, $(3,11)$&$xz,xy$&$(z,xzy), (y,xzy)$&$1$\\
$(3,11)$&$zy$&$(x^{2},x^{2}zy)$&$1$\\
$(5,6)$, $(5,8)$, $(5,9)$, $(5,11)$&$1$&$(xz,xz)$&$1$\\
$(5,8)$, $(5,9)$, $(5,11)$&$x$&$(xz,x^{2}z)$&$1$\\
$(5,9)$, $(5,11)$&$z,y$&$(xz,xzy), (xy,xzy)$&$1$\\
$(5,11)$, $(6,11)$&$x^{2}$&$(zy,x^{2}zy)$&$1$\\
$(5,11)$&$xz,xy$&$(xz,x^{2}zy), (xy,x^{2}zy)$&$1$\\
$(6,8)$, $(6,9)$, $(6,11)$&$1$&$(zy,zy)$&$1$\\
$(6,9)$, $(6,11)$&$x$&$(zy,xzy)$&$1$\\
$(6,11)$&$z,y$&$(x^{2}z,x^{2}zy), (x^{2}y,x^{2}zy)$&$1$\\
$(8,9)$, $(8,11)$&$1$&$(xzy,xzy)$&$1$\\
$(8,11)$&$x$&$(xzy,x^{2}zy)$&$1$\\
$(9,11)$&$1$&$(x^{2}zy,x^{2}zy)$&$1$\\
\bottomrule\end{longtable}\endgroup
Products of the Hom-space basis maps are determined by
\begin{equation}\label{eq:finite-host-product}
 [m]_{ba}[n]_{ac}=[mn\bmod G_{\geq b}]_{bc},
\end{equation}
where the right side is expanded linearly in the preceding basis table.
Noncomposable products are zero. This formula and the multiplication table
specify every structure constant of $F$.

\subsection{Matrices of the simple resolutions}\label{app:finite-matrices}
For $1\leq i\leq24$, let $\alpha_i\in F_1$ be the map whose source, target,
and value at $1$ are listed for $v_i$ in Appendix~\ref{app:presentation}.
Thus $v_i$ is dual to $\alpha_i$ under the componentwise pairing.
For $a\in\I$, put $T_a=e_aF/e_aF_{>0}$.
The ordered vertex list $(\nu_1,\ldots,\nu_r)$ in homological degree $n$ means
\[
 P_n(a)=\bigoplus_{j=1}^r e_{\nu_j}F\langle n\rangle,
\]
where the generator of $F\langle n\rangle$ has internal degree $n$.
The degree-zero list is $(a)$, and $d_0:P_0(a)\to T_a$ is the quotient map.
In a row for $d_n$, the symbols $w_j$ and $u_i$ denote the ordered generators
of $P_n(a)$ and $P_{n-1}(a)$, respectively. Each displayed column is
$d_n(w_j)$; right $F$-linearity specifies the whole map. Every omitted entry
is zero. All lists and all columns are given below.

\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{1}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(1)$\\
1&$(3)$\\
2&$(1)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{1}$\\[2pt]
\addlinespace[3pt]
2&1&$u_{1}\alpha_{2}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{3}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(3)$\\
1&$(1,5)$\\
2&$(1,1,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{2}$\\[2pt]
1&2&$u_{1}\alpha_{3}$\\[2pt]
\addlinespace[3pt]
2&1&$u_{2}\alpha_{4}$\\[2pt]
2&2&$u_{2}\alpha_{5}$\\[2pt]
2&3&$-u_{1}\alpha_{1}+u_{2}\alpha_{6}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{5}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(5)$\\
1&$(1,1,3,6)$\\
2&$(1,3,3,5)$\\
3&$(1,1,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{4}$\\[2pt]
1&2&$u_{1}\alpha_{5}$\\[2pt]
1&3&$u_{1}\alpha_{6}$\\[2pt]
1&4&$u_{1}\alpha_{7}$\\[2pt]
\addlinespace[3pt]
2&1&$-u_{3}\alpha_{2}+u_{4}\alpha_{8}$\\[2pt]
2&2&$-u_{1}\alpha_{1}+u_{4}\alpha_{9}$\\[2pt]
2&3&$-u_{2}\alpha_{1}+u_{4}\alpha_{10}$\\[2pt]
2&4&$-u_{3}\alpha_{3}+u_{4}\alpha_{11}$\\[2pt]
\addlinespace[3pt]
3&1&$-u_{2}\alpha_{2}+6u_{3}\alpha_{2}+u_{4}\alpha_{4}$\\[2pt]
3&2&$-u_{3}\alpha_{2}+u_{4}\alpha_{5}$\\[2pt]
3&3&$-u_{1}\alpha_{1}+u_{4}\alpha_{6}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{6}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(6)$\\
1&$(1,3,3,5,8)$\\
2&$(1,1,3,5,5,6)$\\
3&$(1,1,1,1,3,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{8}$\\[2pt]
1&2&$u_{1}\alpha_{9}$\\[2pt]
1&3&$u_{1}\alpha_{10}$\\[2pt]
1&4&$u_{1}\alpha_{11}$\\[2pt]
1&5&$u_{1}\alpha_{12}$\\[2pt]
\addlinespace[3pt]
2&1&$-u_{2}\alpha_{2}+6u_{3}\alpha_{2}+u_{4}\alpha_{4}$\\[2pt]
2&2&$-u_{3}\alpha_{2}+u_{4}\alpha_{5}$\\[2pt]
2&3&$-u_{1}\alpha_{1}+u_{4}\alpha_{6}$\\[2pt]
2&4&$-u_{2}\alpha_{3}+u_{5}\alpha_{13}$\\[2pt]
2&5&$-u_{3}\alpha_{3}+u_{5}\alpha_{14}$\\[2pt]
2&6&$-u_{4}\alpha_{7}+u_{5}\alpha_{15}$\\[2pt]
\addlinespace[3pt]
3&1&$u_{4}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)$\\[2pt]
3&2&$-\frac{1}{12}u_{4}\alpha_{4}+u_{5}\alpha_{4}$\\[2pt]
3&3&$u_{5}\alpha_{5}$\\[2pt]
3&4&$u_{3}\alpha_{2}-\frac{1}{12}u_{4}\alpha_{4}+u_{6}\alpha_{8}$\\[2pt]
3&5&$\begin{aligned}[t]&u_{1}\alpha_{1}-u_{4}\alpha_{6}+6u_{5}\alpha_{6}\\ &{}+u_{6}\alpha_{9}\end{aligned}$\\[2pt]
3&6&$u_{2}\alpha_{1}-u_{5}\alpha_{6}+u_{6}\alpha_{10}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{8}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(8)$\\
1&$(5,5,6,9)$\\
2&$(1,1,1,1,3,3,5,6,6,8)$\\
3&$(1,1,3,3,3,3,5,5,6)$\\
4&$(1,1,1,1,3,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{13}$\\[2pt]
1&2&$u_{1}\alpha_{14}$\\[2pt]
1&3&$u_{1}\alpha_{15}$\\[2pt]
1&4&$u_{1}\alpha_{16}$\\[2pt]
\addlinespace[3pt]
2&1&$u_{1}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)$\\[2pt]
2&2&$-\frac{1}{12}u_{1}\alpha_{4}+u_{2}\alpha_{4}$\\[2pt]
2&3&$u_{2}\alpha_{5}$\\[2pt]
2&4&$-\frac{1}{12}u_{1}\alpha_{4}+u_{3}\alpha_{8}$\\[2pt]
2&5&$-u_{1}\alpha_{6}+6u_{2}\alpha_{6}+u_{3}\alpha_{9}$\\[2pt]
2&6&$-u_{2}\alpha_{6}+u_{3}\alpha_{10}$\\[2pt]
2&7&$-u_{3}\alpha_{11}+u_{4}\alpha_{17}$\\[2pt]
2&8&$-u_{1}\alpha_{7}+u_{4}\alpha_{18}$\\[2pt]
2&9&$-u_{2}\alpha_{7}+u_{4}\alpha_{19}$\\[2pt]
2&10&$-u_{3}\alpha_{12}+u_{4}\alpha_{20}$\\[2pt]
\addlinespace[3pt]
3&1&$\begin{aligned}[t]&-u_{5}\alpha_{2}-6u_{6}\alpha_{2}+u_{7}\bigl(-12\alpha_{5}-\alpha_{4}\bigr)\\ &{}+u_{8}\alpha_{8}\end{aligned}$\\[2pt]
3&2&$-u_{6}\alpha_{2}-u_{7}\alpha_{5}+u_{9}\alpha_{8}$\\[2pt]
3&3&$-12u_{4}\alpha_{1}-12u_{7}\alpha_{6}+u_{8}\alpha_{9}$\\[2pt]
3&4&$\begin{aligned}[t]&u_{1}\alpha_{1}+u_{4}\alpha_{1}+u_{7}\alpha_{6}\\ &{}+u_{8}\alpha_{10}\end{aligned}$\\[2pt]
3&5&$\begin{aligned}[t]&u_{2}\alpha_{1}-u_{4}\alpha_{1}-u_{7}\alpha_{6}\\ &{}+u_{9}\alpha_{9}\end{aligned}$\\[2pt]
3&6&$u_{3}\alpha_{1}+u_{9}\alpha_{10}$\\[2pt]
3&7&$\begin{aligned}[t]&u_{5}\alpha_{3}-u_{8}\alpha_{11}+6u_{9}\alpha_{11}\\ &{}+u_{10}\alpha_{13}\end{aligned}$\\[2pt]
3&8&$u_{6}\alpha_{3}-u_{9}\alpha_{11}+u_{10}\alpha_{14}$\\[2pt]
3&9&$-u_{7}\alpha_{7}+u_{10}\alpha_{15}$\\[2pt]
\addlinespace[3pt]
4&1&$\begin{aligned}[t]&\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}-\frac{1}{2}u_{5}\alpha_{2}\\ &{}-3u_{6}\alpha_{2}+u_{7}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)\end{aligned}$\\[2pt]
4&2&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}+\frac{3}{2}u_{5}\alpha_{2}\\ &{}-9u_{6}\alpha_{2}-\frac{1}{12}u_{7}\alpha_{4}+u_{8}\alpha_{4}\end{aligned}$\\[2pt]
4&3&$u_{6}\alpha_{2}+u_{8}\alpha_{5}$\\[2pt]
4&4&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}+\frac{1}{2}u_{5}\alpha_{2}\\ &{}-3u_{6}\alpha_{2}-\frac{1}{12}u_{7}\alpha_{4}+u_{9}\alpha_{8}\end{aligned}$\\[2pt]
4&5&$\begin{aligned}[t]&-u_{1}\alpha_{1}+12u_{2}\alpha_{1}-u_{7}\alpha_{6}\\ &{}+6u_{8}\alpha_{6}+u_{9}\alpha_{9}\end{aligned}$\\[2pt]
4&6&$-u_{2}\alpha_{1}-u_{8}\alpha_{6}+u_{9}\alpha_{10}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{9}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(9)$\\
1&$(5,6,6,8,11)$\\
2&$(1,1,3,3,3,3,5,5,6,8,8,9)$\\
3&$(1,1,1,1,3,3,5,5,5,5,6,6)$\\
4&$(1,1,1,1,1,1,3,3,3,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{17}$\\[2pt]
1&2&$u_{1}\alpha_{18}$\\[2pt]
1&3&$u_{1}\alpha_{19}$\\[2pt]
1&4&$u_{1}\alpha_{20}$\\[2pt]
1&5&$u_{1}\alpha_{21}$\\[2pt]
\addlinespace[3pt]
2&1&$u_{1}\bigl(-12\alpha_{5}-\alpha_{4}\bigr)+u_{2}\alpha_{8}$\\[2pt]
2&2&$-u_{1}\alpha_{5}+u_{3}\alpha_{8}$\\[2pt]
2&3&$-12u_{1}\alpha_{6}+u_{2}\alpha_{9}$\\[2pt]
2&4&$u_{1}\alpha_{6}+u_{2}\alpha_{10}$\\[2pt]
2&5&$-u_{1}\alpha_{6}+u_{3}\alpha_{9}$\\[2pt]
2&6&$u_{3}\alpha_{10}$\\[2pt]
2&7&$-u_{2}\alpha_{11}+6u_{3}\alpha_{11}+u_{4}\alpha_{13}$\\[2pt]
2&8&$-u_{3}\alpha_{11}+u_{4}\alpha_{14}$\\[2pt]
2&9&$-u_{1}\alpha_{7}+u_{4}\alpha_{15}$\\[2pt]
2&10&$-u_{2}\alpha_{12}+u_{5}\alpha_{22}$\\[2pt]
2&11&$-u_{3}\alpha_{12}+u_{5}\alpha_{23}$\\[2pt]
2&12&$-u_{4}\alpha_{16}+u_{5}\alpha_{24}$\\[2pt]
\addlinespace[3pt]
3&1&$\begin{aligned}[t]&\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}-\frac{1}{2}u_{5}\alpha_{2}\\ &{}-3u_{6}\alpha_{2}+u_{7}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)\end{aligned}$\\[2pt]
3&2&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}+\frac{3}{2}u_{5}\alpha_{2}\\ &{}-9u_{6}\alpha_{2}-\frac{1}{12}u_{7}\alpha_{4}+u_{8}\alpha_{4}\end{aligned}$\\[2pt]
3&3&$u_{6}\alpha_{2}+u_{8}\alpha_{5}$\\[2pt]
3&4&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{2}+\frac{1}{2}u_{4}\alpha_{2}+\frac{1}{2}u_{5}\alpha_{2}\\ &{}-3u_{6}\alpha_{2}-\frac{1}{12}u_{7}\alpha_{4}+u_{9}\alpha_{8}\end{aligned}$\\[2pt]
3&5&$\begin{aligned}[t]&-u_{1}\alpha_{1}+12u_{2}\alpha_{1}-u_{7}\alpha_{6}\\ &{}+6u_{8}\alpha_{6}+u_{9}\alpha_{9}\end{aligned}$\\[2pt]
3&6&$-u_{2}\alpha_{1}-u_{8}\alpha_{6}+u_{9}\alpha_{10}$\\[2pt]
3&7&$\frac{1}{12}u_{3}\alpha_{3}+u_{4}\alpha_{3}+u_{10}\bigl(\alpha_{14}+\frac{1}{12}\alpha_{13}\bigr)$\\[2pt]
3&8&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{3}+u_{5}\alpha_{3}-\frac{1}{12}u_{10}\alpha_{13}\\ &{}+u_{11}\alpha_{13}\end{aligned}$\\[2pt]
3&9&$u_{6}\alpha_{3}+u_{11}\alpha_{14}$\\[2pt]
3&10&$\begin{aligned}[t]&-\frac{1}{12}u_{3}\alpha_{3}+u_{9}\alpha_{11}-\frac{1}{12}u_{10}\alpha_{13}\\ &{}+u_{12}\alpha_{17}\end{aligned}$\\[2pt]
3&11&$\begin{aligned}[t]&u_{7}\alpha_{7}-u_{10}\alpha_{15}+6u_{11}\alpha_{15}\\ &{}+u_{12}\alpha_{18}\end{aligned}$\\[2pt]
3&12&$u_{8}\alpha_{7}-u_{11}\alpha_{15}+u_{12}\alpha_{19}$\\[2pt]
\addlinespace[3pt]
4&1&$u_{7}\bigl(\alpha_{5}+\frac{1}{24}\alpha_{4}\bigr)$\\[2pt]
4&2&$u_{8}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)$\\[2pt]
4&3&$-\frac{1}{24}u_{7}\alpha_{4}-\frac{1}{12}u_{8}\alpha_{4}+u_{9}\alpha_{4}$\\[2pt]
4&4&$u_{9}\alpha_{5}$\\[2pt]
4&5&$\begin{aligned}[t]&u_{5}\alpha_{2}+6u_{6}\alpha_{2}+\frac{1}{4}u_{7}\alpha_{4}\\ &{}-\frac{1}{2}u_{8}\alpha_{4}+u_{10}\bigl(-12\alpha_{5}-\alpha_{4}\bigr)+u_{11}\alpha_{8}\end{aligned}$\\[2pt]
4&6&$\begin{aligned}[t]&u_{6}\alpha_{2}+\frac{1}{12}u_{7}\alpha_{4}+\frac{1}{12}u_{8}\alpha_{4}\\ &{}-u_{10}\alpha_{5}+u_{12}\alpha_{8}\end{aligned}$\\[2pt]
4&7&$\begin{aligned}[t]&12u_{4}\alpha_{1}-6u_{7}\alpha_{6}-6u_{8}\alpha_{6}\\ &{}+36u_{9}\alpha_{6}-12u_{10}\alpha_{6}+u_{11}\alpha_{9}\end{aligned}$\\[2pt]
4&8&$\begin{aligned}[t]&-u_{1}\alpha_{1}-u_{4}\alpha_{1}+u_{7}\alpha_{6}\\ &{}-6u_{9}\alpha_{6}+u_{10}\alpha_{6}+u_{11}\alpha_{10}\end{aligned}$\\[2pt]
4&9&$\begin{aligned}[t]&-u_{2}\alpha_{1}+u_{4}\alpha_{1}+u_{8}\alpha_{6}\\ &{}-6u_{9}\alpha_{6}-u_{10}\alpha_{6}+u_{12}\alpha_{9}\end{aligned}$\\[2pt]
4&10&$-u_{3}\alpha_{1}+u_{9}\alpha_{6}+u_{12}\alpha_{10}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\Needspace{7\baselineskip}
\subsubsection*{The simple $T_{11}$}
\begin{center}\begin{tabular}{cl}\toprule $n$&Ordered vertex list of $P_n$\\\midrule
0&$(11)$\\
1&$(8,8,9)$\\
2&$(5,5,5,5,6,6)$\\
3&$(1,1,1,1,1,1,3,3,3,3)$\\
\bottomrule\end{tabular}\end{center}
\begin{longtable}{ccp{.82\linewidth}}\toprule $n$&$j$&$d_n(w_j)$\\\midrule\endhead
1&1&$u_{1}\alpha_{22}$\\[2pt]
1&2&$u_{1}\alpha_{23}$\\[2pt]
1&3&$u_{1}\alpha_{24}$\\[2pt]
\addlinespace[3pt]
2&1&$u_{1}\bigl(\alpha_{14}+\frac{1}{12}\alpha_{13}\bigr)$\\[2pt]
2&2&$-\frac{1}{12}u_{1}\alpha_{13}+u_{2}\alpha_{13}$\\[2pt]
2&3&$u_{2}\alpha_{14}$\\[2pt]
2&4&$-\frac{1}{12}u_{1}\alpha_{13}+u_{3}\alpha_{17}$\\[2pt]
2&5&$-u_{1}\alpha_{15}+6u_{2}\alpha_{15}+u_{3}\alpha_{18}$\\[2pt]
2&6&$-u_{2}\alpha_{15}+u_{3}\alpha_{19}$\\[2pt]
\addlinespace[3pt]
3&1&$u_{1}\bigl(\alpha_{5}+\frac{1}{24}\alpha_{4}\bigr)$\\[2pt]
3&2&$u_{2}\bigl(\alpha_{5}+\frac{1}{12}\alpha_{4}\bigr)$\\[2pt]
3&3&$-\frac{1}{24}u_{1}\alpha_{4}-\frac{1}{12}u_{2}\alpha_{4}+u_{3}\alpha_{4}$\\[2pt]
3&4&$u_{3}\alpha_{5}$\\[2pt]
3&5&$\begin{aligned}[t]&\frac{1}{4}u_{1}\alpha_{4}-\frac{1}{2}u_{2}\alpha_{4}+u_{4}\bigl(-12\alpha_{5}-\alpha_{4}\bigr)\\ &{}+u_{5}\alpha_{8}\end{aligned}$\\[2pt]
3&6&$\begin{aligned}[t]&\frac{1}{12}u_{1}\alpha_{4}+\frac{1}{12}u_{2}\alpha_{4}-u_{4}\alpha_{5}\\ &{}+u_{6}\alpha_{8}\end{aligned}$\\[2pt]
3&7&$\begin{aligned}[t]&-6u_{1}\alpha_{6}-6u_{2}\alpha_{6}+36u_{3}\alpha_{6}\\ &{}-12u_{4}\alpha_{6}+u_{5}\alpha_{9}\end{aligned}$\\[2pt]
3&8&$\begin{aligned}[t]&u_{1}\alpha_{6}-6u_{3}\alpha_{6}+u_{4}\alpha_{6}\\ &{}+u_{5}\alpha_{10}\end{aligned}$\\[2pt]
3&9&$\begin{aligned}[t]&u_{2}\alpha_{6}-6u_{3}\alpha_{6}-u_{4}\alpha_{6}\\ &{}+u_{6}\alpha_{9}\end{aligned}$\\[2pt]
3&10&$u_{3}\alpha_{6}+u_{6}\alpha_{10}$\\[2pt]
\addlinespace[3pt]
\bottomrule\end{longtable}
\subsection{Quadratic identities in the matrices}\label{app:finite-quadratics}
The identity $d_0d_1=0$ follows because every column of $d_1$ lies in
$F_{>0}$. For $n\geq2$, to check $d_{n-1}d_n=0$, substitute the columns above and use
\eqref{eq:finite-host-product}. The nonzero formal entries, before reduction
in $F$, are scalar multiples of the following polynomials. Each polynomial
is zero in $F$. In the second column we give its value at $1$, before combining
the displayed terms; the target truncation has already been applied to each
term. Thus the second column explicitly verifies every quadratic identity
used in the matrix products. Entries that cancel as formal polynomials
already vanish before this reduction.

\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{rp{.54\linewidth}p{.35\linewidth}}\toprule &Polynomial&Value at $1$\\\midrule\endhead
1&$\alpha_{1}\alpha_{2}$&$0$\\[2pt]
2&$\alpha_{3}\alpha_{4}$&$0$\\[2pt]
3&$\alpha_{3}\alpha_{5}$&$0$\\[2pt]
4&$\alpha_{2}\alpha_{1}-\alpha_{3}\alpha_{6}$&$x-x=0$\\[2pt]
5&$\alpha_{6}\alpha_{2}-\alpha_{7}\alpha_{8}$&$x^{2}-x^{2}=0$\\[2pt]
6&$\alpha_{4}\alpha_{1}-\alpha_{7}\alpha_{9}$&$y-y=0$\\[2pt]
7&$\alpha_{5}\alpha_{1}-\alpha_{7}\alpha_{10}$&$z-z=0$\\[2pt]
8&$\alpha_{6}\alpha_{3}-\alpha_{7}\alpha_{11}$&$x-x=0$\\[2pt]
9&$\alpha_{9}\alpha_{2}-6\alpha_{10}\alpha_{2}-\alpha_{11}\alpha_{4}$&$6xz+xy-6xz-xy=0$\\[2pt]
10&$\alpha_{10}\alpha_{2}-\alpha_{11}\alpha_{5}$&$xz-xz=0$\\[2pt]
11&$\alpha_{8}\alpha_{1}-\alpha_{11}\alpha_{6}$&$x^{2}-x^{2}=0$\\[2pt]
12&$\alpha_{9}\alpha_{3}-\alpha_{12}\alpha_{13}$&$y-y=0$\\[2pt]
13&$\alpha_{10}\alpha_{3}-\alpha_{12}\alpha_{14}$&$z-z=0$\\[2pt]
14&$\alpha_{11}\alpha_{7}-\alpha_{12}\alpha_{15}$&$x-x=0$\\[2pt]
15&$\alpha_{3}\alpha_{4}+12\alpha_{3}\alpha_{5}$&$0$\\[2pt]
16&$\alpha_{13}\alpha_{4}+12\alpha_{13}\alpha_{5}$&$12zy-12zy=0$\\[2pt]
17&$\alpha_{13}\alpha_{4}-12\alpha_{14}\alpha_{4}$&$12zy-12zy=0$\\[2pt]
18&$\alpha_{14}\alpha_{5}$&$0$\\[2pt]
19&$\alpha_{13}\alpha_{4}-12\alpha_{15}\alpha_{8}$&$12zy-12zy=0$\\[2pt]
20&$\alpha_{13}\alpha_{6}-6\alpha_{14}\alpha_{6}-\alpha_{15}\alpha_{9}$&$6xz+xy-6xz-xy=0$\\[2pt]
21&$\alpha_{14}\alpha_{6}-\alpha_{15}\alpha_{10}$&$xz-xz=0$\\[2pt]
22&$\alpha_{15}\alpha_{11}-\alpha_{16}\alpha_{17}$&$x^{2}-x^{2}=0$\\[2pt]
23&$\alpha_{13}\alpha_{7}-\alpha_{16}\alpha_{18}$&$y-y=0$\\[2pt]
24&$\alpha_{14}\alpha_{7}-\alpha_{16}\alpha_{19}$&$z-z=0$\\[2pt]
25&$\alpha_{15}\alpha_{12}-\alpha_{16}\alpha_{20}$&$x-x=0$\\[2pt]
26&$\alpha_{9}\alpha_{2}+6\alpha_{10}\alpha_{2}-\alpha_{11}\alpha_{4}-12\alpha_{11}\alpha_{5}$&$6xz+xy+6xz-xy-12xz=0$\\[2pt]
27&$\alpha_{17}\alpha_{4}+12\alpha_{17}\alpha_{5}-\alpha_{18}\alpha_{8}$&$x^{2}y+12x^{2}z-12x^{2}z-x^{2}y=0$\\[2pt]
28&$\alpha_{17}\alpha_{5}-\alpha_{19}\alpha_{8}$&$x^{2}z-x^{2}z=0$\\[2pt]
29&$\alpha_{17}\alpha_{6}-\frac{1}{12}\alpha_{18}\alpha_{9}$&$zy-zy=0$\\[2pt]
30&$\alpha_{17}\alpha_{6}+\alpha_{18}\alpha_{10}$&$zy-zy=0$\\[2pt]
31&$\alpha_{17}\alpha_{6}-\alpha_{19}\alpha_{9}$&$zy-zy=0$\\[2pt]
32&$\alpha_{19}\alpha_{10}$&$0$\\[2pt]
33&$\alpha_{18}\alpha_{11}-6\alpha_{19}\alpha_{11}-\alpha_{20}\alpha_{13}$&$6xz+xy-6xz-xy=0$\\[2pt]
34&$\alpha_{19}\alpha_{11}-\alpha_{20}\alpha_{14}$&$xz-xz=0$\\[2pt]
35&$\alpha_{17}\alpha_{7}-\alpha_{20}\alpha_{15}$&$x^{2}-x^{2}=0$\\[2pt]
36&$\alpha_{18}\alpha_{12}-\alpha_{21}\alpha_{22}$&$y-y=0$\\[2pt]
37&$\alpha_{19}\alpha_{12}-\alpha_{21}\alpha_{23}$&$z-z=0$\\[2pt]
38&$\alpha_{20}\alpha_{16}-\alpha_{21}\alpha_{24}$&$x-x=0$\\[2pt]
39&$\alpha_{9}\alpha_{3}+12\alpha_{10}\alpha_{3}-\alpha_{12}\alpha_{13}-12\alpha_{12}\alpha_{14}$&$y+12z-y-12z=0$\\[2pt]
40&$\alpha_{22}\alpha_{13}+12\alpha_{22}\alpha_{14}$&$12zy-12zy=0$\\[2pt]
41&$\alpha_{22}\alpha_{13}-12\alpha_{23}\alpha_{13}$&$12zy-12zy=0$\\[2pt]
42&$\alpha_{23}\alpha_{14}$&$0$\\[2pt]
43&$\alpha_{22}\alpha_{13}-12\alpha_{24}\alpha_{17}$&$12zy-12zy=0$\\[2pt]
44&$\alpha_{22}\alpha_{15}-6\alpha_{23}\alpha_{15}-\alpha_{24}\alpha_{18}$&$6xz+xy-6xz-xy=0$\\[2pt]
45&$\alpha_{23}\alpha_{15}-\alpha_{24}\alpha_{19}$&$xz-xz=0$\\[2pt]
46&$\alpha_{3}\alpha_{4}+24\alpha_{3}\alpha_{5}$&$0$\\[2pt]
47&$\alpha_{13}\alpha_{4}+24\alpha_{13}\alpha_{5}+12\alpha_{14}\alpha_{4}+288\alpha_{14}\alpha_{5}$&$12zy-24zy+12zy=0$\\[2pt]
48&$\alpha_{3}\alpha_{4}+\frac{48}{7}\alpha_{3}\alpha_{5}$&$0$\\[2pt]
49&$\alpha_{13}\alpha_{4}+\frac{48}{7}\alpha_{13}\alpha_{5}+\frac{12}{7}\alpha_{14}\alpha_{4}-\frac{48}{7}\alpha_{15}\alpha_{8}$&$12zy-\frac{48}{7}zy+\frac{12}{7}zy-\frac{48}{7}zy=0$\\[2pt]
50&$\alpha_{13}\alpha_{5}+\alpha_{14}\alpha_{4}$&$-zy+zy=0$\\[2pt]
\bottomrule\end{longtable}\endgroup
\subsection{Nonzero minors and exactness}\label{app:finite-minors}
For fixed $a,n,q,b$, let $D_{a,n;q,b}$ be the matrix of $d_n$ from
$(P_n(a))_qe_b$ to $(P_{n-1}(a))_qe_b$. Its ordered basis consists of pairs
$(j,m)$, where $j$ is a generator index and $[m]_{\nu_jb}$ is a Hom-space basis
map of degree $q-n$. Order these pairs first by $j$, then by the displayed
order $\mathcal B$. The same rule, with $n-1$ in place of $n$, orders the rows.
Consequently the preceding tables specify the entries of every $D_{a,n;q,b}$.
Every domain block has $n\leq q\leq n+10$, since $F_i=0$ outside
$0\leq i\leq10$. Each endpoint is one of the seven elements of $\I$.
These are the complete finite ranges for the block calculation.

The following tables give nonzero minors for all its positive-rank blocks.
The notation $q:\{b_1,\ldots,b_s\}$ lists all blocks $(q,b_i)$ to which
that row applies. The column headed $m\times d$ is the number of rows and
columns of the full block. The ordered lists $I,J$ select rows and columns
of the minor, starting at $1$. Its rank lower bound is $|I|=|J|$.
The listed determinant is $\det D_{a,n;q,b}[I,J]$ in these orders.
An interval such as $1,\ldots,4$ denotes all four indices.

\Needspace{7\baselineskip}
\subsubsection*{$a=1$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{3\}$; $2:\{5\}$; $3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=1$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1\}$; $3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=3$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{1,5\}$; $2:\{6\}$; $3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$2:\{3\}$; $3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$1\times2$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=3$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1\}$; $3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{3\}$; $3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=5$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{1\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$1:\{3,6\}$; $2:\{8\}$; $3:\{9\}$; $4:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$2:\{1,5\}$; $3:\{3,6\}$; $4:\{5,8\}$; $5:\{6,9\}$; $6:\{8,11\}$; $7:\{9\}$; $8:\{11\}$&$1\times2$&$1$&$1$&$1$\\[2pt]
$2:\{3\}$; $3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=5$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1,5\}$; $3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$2:\{3\}$; $3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$2\times2$&$1$&$1$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=5$, $n=3$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=6$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{1,5,8\}$; $2:\{9\}$; $3:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$1:\{3\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{1,5\}$; $3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{3,6\}$; $3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$1\times2$&$1$&$1$&$1$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$2\times6$&$1,2$&$1,2$&$-1$\\[2pt]
$3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$1\times3$&$1$&$1$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=6$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1,5\}$; $3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$2:\{3,6\}$; $3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$2\times6$&$1,2$&$1,2$&$-1$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$6\times6$&$1,\ldots,4$&$1,\ldots,4$&$-1$\\[2pt]
$3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$3\times2$&$1,2$&$1,2$&$1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=6$, $n=3$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$6\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$6\times2$&$1,2$&$1,2$&$1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=8$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{5\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$1:\{6,9\}$; $2:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$2:\{1\}$&$1\times5$&$1$&$1$&$-1$\\[2pt]
$2:\{3,6\}$; $3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{5,8\}$; $3:\{6,9\}$; $4:\{8,11\}$; $5:\{9\}$; $6:\{11\}$&$1\times2$&$1$&$1$&$1$\\[2pt]
$3:\{1,5\}$; $4:\{3,6\}$; $5:\{5,8\}$; $6:\{6,9\}$; $7:\{8,11\}$; $8:\{9\}$; $9:\{11\}$&$2\times6$&$1,2$&$1,2$&$-1$\\[2pt]
$3:\{3\}$; $4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$1\times6$&$1$&$1$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=8$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1\}$&$5\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$2:\{3,6\}$; $3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$2:\{5,8\}$; $3:\{9\}$; $4:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$3:\{1\}$&$6\times6$&$1,\ldots,4$&$1,\ldots,4$&$1$\\[2pt]
$3:\{3\}$&$6\times9$&$1,\ldots,5$&$1,\ldots,5$&$\frac{-1}{12}$\\[2pt]
$3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$6\times6$&$1,\ldots,4$&$1,\ldots,4$&$-1$\\[2pt]
$3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$2\times2$&$1$&$1$&$-1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$1\times6$&$1$&$1$&$1$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$6\times8$&$1,\ldots,4$&$1,\ldots,4$&$1$\\[2pt]
$4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$6\times10$&$1,\ldots,5$&$1,\ldots,5$&$\frac{-1}{12}$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=8$, $n=3$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$3:\{1,5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$6\times2$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{3\}$&$9\times4$&$1,\ldots,4$&$1,\ldots,4$&$12$\\[2pt]
$3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$6\times9$&$1,\ldots,5$&$1,\ldots,5$&$1$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$8\times6$&$1,\ldots,4$&$1,\ldots,4$&$-1$\\[2pt]
$4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$10\times5$&$1,\ldots,5$&$1,\ldots,5$&$-12$\\[2pt]
$5:\{1\}$; $6:\{3\}$; $7:\{5\}$; $8:\{6\}$; $9:\{8\}$; $10:\{9\}$; $11:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=8$, $n=4$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$9\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$6\times2$&$1,2$&$1,2$&$1$\\[2pt]
$5:\{1\}$; $6:\{3\}$; $7:\{5\}$; $8:\{6\}$; $9:\{8\}$; $10:\{9\}$; $11:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=9$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{5,8,11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$1:\{6\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{1\}$&$2\times4$&$1,2$&$1,2$&$1$\\[2pt]
$2:\{3\}$&$1\times5$&$1$&$1$&$1$\\[2pt]
$2:\{5,8\}$; $3:\{9\}$; $4:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{6,9\}$; $3:\{11\}$&$1\times2$&$1$&$1$&$1$\\[2pt]
$3:\{1\}$&$1\times6$&$1$&$1$&$1$\\[2pt]
$3:\{3\}$&$2\times6$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{5\}$; $4:\{3,6\}$; $5:\{5,8\}$; $6:\{6,9\}$; $7:\{8,11\}$; $8:\{9\}$; $9:\{11\}$&$1\times7$&$1$&$1$&$1$\\[2pt]
$3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$2\times6$&$1,2$&$1,2$&$-1$\\[2pt]
$3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$1\times3$&$1$&$1$&$1$\\[2pt]
$4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$2\times8$&$1,2$&$1,2$&$1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=9$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{1\}$&$4\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$2:\{3\}$&$5\times4$&$1,\ldots,4$&$1,\ldots,4$&$1$\\[2pt]
$2:\{5,8\}$; $3:\{9\}$; $4:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$2:\{6,9\}$; $3:\{11\}$&$2\times1$&$1$&$1$&$-1$\\[2pt]
$3:\{1\}$&$6\times9$&$1,\ldots,5$&$1,\ldots,5$&$1$\\[2pt]
$3:\{3,6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$6\times6$&$1,\ldots,4$&$1,\ldots,4$&$-1$\\[2pt]
$3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$7\times10$&$1,\ldots,6$&$1,\ldots,6$&$-1$\\[2pt]
$3:\{8\}$; $4:\{9\}$; $5:\{11\}$&$3\times2$&$1,2$&$1,2$&$1$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$2\times8$&$1,2$&$1,2$&$-1$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$7\times14$&$1,\ldots,6$&$1,\ldots,5,10$&$1$\\[2pt]
$4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$8\times10$&$1,\ldots,6$&$1,\ldots,4,7,8$&$1$\\[2pt]
$5:\{1\}$; $6:\{3\}$; $7:\{5\}$; $8:\{6\}$; $9:\{8\}$; $10:\{9\}$; $11:\{11\}$&$1\times5$&$1$&$1$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=9$, $n=3$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$3:\{1\}$&$9\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$3:\{3,6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$6\times2$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{5\}$; $4:\{6\}$; $5:\{8\}$; $6:\{9\}$; $7:\{11\}$&$10\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$8\times12$&$1,\ldots,6$&$1,\ldots,3,5,9,10$&$\frac{1}{12}$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$14\times12$&$1,\ldots,8$&$1,\ldots,8$&$\frac{1}{144}$\\[2pt]
$4:\{5\}$; $5:\{6\}$; $6:\{8\}$; $7:\{9\}$; $8:\{11\}$&$10\times4$&$1,\ldots,4$&$1,\ldots,4$&$1$\\[2pt]
$5:\{1\}$; $6:\{3\}$; $7:\{5\}$; $8:\{6\}$; $9:\{8\}$; $10:\{9\}$; $11:\{11\}$&$5\times8$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=9$, $n=4$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$4:\{1\}$; $5:\{3\}$; $6:\{5\}$; $7:\{6\}$; $8:\{8\}$; $9:\{9\}$; $10:\{11\}$&$12\times6$&$1,\ldots,5,7$&$1,\ldots,6$&$\frac{1}{24}$\\[2pt]
$4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$12\times4$&$1,\ldots,4$&$1,\ldots,4$&$12$\\[2pt]
$5:\{1\}$; $6:\{3\}$; $7:\{5\}$; $8:\{6\}$; $9:\{8\}$; $10:\{9\}$; $11:\{11\}$&$8\times4$&$1,\ldots,4$&$1,\ldots,4$&$12$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=11$, $n=1$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$1:\{8\}$; $2:\{9\}$; $3:\{11\}$&$2\times2$&$1,2$&$1,2$&$-1$\\[2pt]
$1:\{9\}$; $2:\{8,11\}$; $3:\{9\}$; $4:\{11\}$&$1\times1$&$1$&$1$&$1$\\[2pt]
$2:\{5\}$; $3:\{3,6\}$; $4:\{1,5,8\}$; $5:\{3,6,9\}$; $6:\{5,8,11\}$; $7:\{6,9\}$; $8:\{8,11\}$; $9:\{9\}$; $10:\{11\}$&$1\times5$&$1$&$1$&$-1$\\[2pt]
$2:\{6\}$; $3:\{5,8\}$; $4:\{6,9\}$; $5:\{8,11\}$; $6:\{9\}$; $7:\{11\}$&$2\times4$&$1,2$&$1,2$&$-1$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=11$, $n=2$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$2:\{5\}$; $3:\{6\}$; $4:\{8\}$; $5:\{9\}$; $6:\{11\}$&$5\times4$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
$2:\{6\}$; $3:\{5,8\}$; $4:\{6,9\}$; $5:\{8,11\}$; $6:\{9\}$; $7:\{11\}$&$4\times2$&$1,2$&$1,2$&$1$\\[2pt]
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$4\times10$&$1,\ldots,4$&$1,3,7,8$&$\frac{1}{12}$\\[2pt]
$3:\{3\}$; $4:\{1,5\}$; $5:\{3,6\}$; $6:\{5,8\}$; $7:\{6,9\}$; $8:\{8,11\}$; $9:\{9\}$; $10:\{11\}$&$5\times8$&$1,\ldots,4$&$1,\ldots,4$&$\frac{1}{12}$\\[2pt]
\bottomrule\end{longtable}\endgroup
\Needspace{7\baselineskip}
\subsubsection*{$a=11$, $n=3$}
\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{p{.33\linewidth}cp{.20\linewidth}p{.20\linewidth}r}\toprule $q:\{b\}$&$m\times d$&$I$&$J$&Determinant\\\midrule\endhead
$3:\{1\}$; $4:\{3\}$; $5:\{5\}$; $6:\{6\}$; $7:\{8\}$; $8:\{9\}$; $9:\{11\}$&$10\times6$&$1,\ldots,6$&$1,\ldots,6$&$\frac{1}{16}$\\[2pt]
$3:\{3\}$; $4:\{1,5\}$; $5:\{3,6\}$; $6:\{5,8\}$; $7:\{6,9\}$; $8:\{8,11\}$; $9:\{9\}$; $10:\{11\}$&$8\times4$&$1,\ldots,4$&$1,\ldots,4$&$12$\\[2pt]
\bottomrule\end{longtable}\endgroup
Summing the orders of the displayed minors over all $(q,b)$ gives the
following numbers $r_n$. For $n=0$, the augmentation has rank $r_0=1$.
The dimensions $\dim P_n$ follow by summing the Hom-space basis table over
the ordered vertex lists.

\begin{center}\small\begin{tabular}{cll}\toprule $a$&$(\dim P_0,\dim P_1,\ldots)$&$(r_0,r_1,\ldots)$\\\midrule
1&$(7,13,7)$&$(1,6,7)$\\
3&$(13,39,27)$&$(1,12,27)$\\
5&$(32,69,65,27)$&$(1,31,38,27)$\\
6&$(42,120,133,54)$&$(1,41,79,54)$\\
8&$(55,161,225,172,54)$&$(1,54,107,118,54)$\\
9&$(55,219,337,266,94)$&$(1,54,165,172,94)$\\
11&$(48,165,212,94)$&$(1,47,118,94)$\\
\bottomrule\end{tabular}\end{center}
Put $r_{\ell+1}=0$ after the last term $P_\ell$ of each displayed complex.
In every position, the last table gives
\[
 r_n+r_{n+1}=\dim P_n.
\]
The minors give $\operatorname{rank}d_n\geq r_n$. Since
$d_nd_{n+1}=0$, one also has
\[
 \operatorname{rank}d_n+\operatorname{rank}d_{n+1}\leq\dim P_n.
\]
The two inequalities force equality throughout. Thus
$\operatorname{im}d_{n+1}=\ker d_n$ at every term, and $d_\ell$ is injective.
Every matrix entry of a positive differential lies in $F_1$, so the resolutions
are minimal, and every generator of $P_n$ has degree $n$.
This proves Koszulity directly. Exactness at $P_0$ also gives
$F_{>0}=F_1F$; comparison of homogeneous degrees gives
$F_n=F_1F_{n-1}$ for $n\geq1$. All matrix minors remain nonzero after extension
from $\mathbb Q$ to any characteristic-zero field.

\clearpage
\phantomsection

\medskip
\begingroup\small
\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent\textit{Email address:}\enspace
\mbox{\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}\par
\endgroup
\end{document}